\documentclass[12pt,oneside,openany]{report}
\usepackage[paperwidth=6.3in,paperheight=9.3in,margin=.84in,headheight=15pt,headsep=12pt,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{xcolor,microtype,fancyhdr}
\renewcommand{\chaptermark}[1]{\markboth{Chapter \thechapter}{}}

\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Var}{Var}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\one}{\mathbf{1}}
\makeatletter
\def\@makechapterhead#1{\vspace*{4pt}{\parindent\z@\raggedright\normalfont
  \ifnum\c@secnumdepth>\m@ne
  \large\sffamily\bfseries\color{deepteal}\@chapapp\space\thechapter\par\nobreak\vskip 6pt\fi
  \interlinepenalty\@M\huge\bfseries\color{deepteal}#1\par\nobreak\vskip 20pt}}
\def\@makeschapterhead#1{\vspace*{4pt}{\parindent\z@\raggedright\normalfont
  \interlinepenalty\@M\huge\bfseries\color{deepteal}#1\par\nobreak\vskip 20pt}}
\makeatother
\definecolor{deepteal}{HTML}{005957}
\usepackage[colorlinks=true,allcolors=deepteal,pdfauthor={David Ganz},
pdftitle={Sharp Hilbert distortion of flat tori and their finite subgroups}]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}

\newcommand{\cH}{\mathcal H}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\cov}{\operatorname{Cov}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\spn}{\operatorname{span}}

\theoremstyle{plain}\newtheorem{assumption}[theorem]{Input}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\id}{\mathrm{Id}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\papertitle}{Sharp Hilbert distortion of flat tori and their finite subgroups}
\newcommand{\paperabstract}{Every $n$-dimensional Euclidean flat torus admits a bi-Lipschitz embedding into $\mathbb R^{O(n\log(2n))}$ with distortion $O(\sqrt n)$. This matches the worst-case lower bound of Khot and Naor. We construct a random dual frequency by subtracting two lifts of the same Haar point. A minimax argument controls its second moment, and Gaussian smoothing gives separation. A single normalization of a lattice filtration gives a dimension bound independent of the aspect ratio. We give finite witnesses for distortion into every $L_q$ with $1\le q<\infty$, a transition law for random cyclic metrics and sharp bounds for powers of cycles with a prescribed number of generators. For normed tori we obtain a bound in terms of the isotropic outer radius, sharp under a symmetry hypothesis. The outer radius upper bound assumes a covering theorem of Letwin, Reis and Rothvoss and the dimension-free Poincaré inequality. A comparison by section and quotient volumes within a factor $O(\log^{5/2}(2n))$ uses only the covering input, as do the vector and Schatten ball estimates for $p>2$. The Euclidean theorem is independent of both assumptions.}
\title{\papertitle}
\author{David Ganz}
\date{13 December 2026}
\begin{document}
\thispagestyle{empty}
{\small\sffamily\bfseries\color{deepteal}METRIC GEOMETRY\hfill13 December 2026\par}
\vspace{1em}
{\raggedright\fontsize{23}{26}\selectfont\bfseries\color{deepteal}\papertitle\par}
\vspace{.7em}\noindent David Ganz \quad{\small contributor}\par
\vspace{.8em}\hrule\vspace{.8em}
\noindent{\small\sffamily\bfseries\color{deepteal} ABSTRACT}\par\smallskip
\noindent{\small\paperabstract\par}
\par\vfill
\noindent{\small\raggedright David Ganz directed the project and supplied research notes. OpenAI Codex developed the exposition, additional arguments and internal checks. The manuscript has had no independent peer review or formal verification.\par}
\clearpage\begingroup\linespread{1.065}\selectfont\tableofcontents\clearpage\endgroup

\chapter{The distortion problem}\label{ch:intro}

Consider the problem of assigning Euclidean coordinates to points of a flat torus so that the distances between points change as little as possible. For a rectangular torus the product of the usual circle embeddings suffices. On a general torus a shortest vector in a coset may involve cancellation among many basis vectors. Applying the circle construction independently in the coordinates of a badly conditioned basis can give an arbitrarily poor bound even in dimension two.

Let $\Lambda$ be a lattice of full rank in $\R^n$. Equip $\T_\Lambda=\R^n/\Lambda$ with the distance
\[
 d_\Lambda(x,y)=\delta_\Lambda(x-y),\qquad
 \delta_\Lambda(x)=\min_{\lambda\in\Lambda}|x-\lambda|,
\]
where $|\cdot|$ is Euclidean length. We use the same notation for vectors and their classes. A map $f$ has distortion at most $D$ if there is an $a>0$ such that for every pair
\[
 a\,d(x,y)\le\norm{f(x)-f(y)}\le Da\,d(x,y).
\]
For a metric space $X$, let $c_q(X)$ denote the infimum of distortions into real $L_q$ spaces. We write $c_2$ for Hilbert distortion. Complex coordinate maps into $\C^m$ are viewed in $\R^{2m}$ with the same distances.

\begin{theorem}[Euclidean tori]\label{th:main}
For each $n\ge1$ and each full lattice $\Lambda\subset\R^n$ there exists a smooth map $f:\T_\Lambda\to\R^m$, with
\[
 m\le C n\log(2n),\qquad
 d_\Lambda(x,y)\le |f(x)-f(y)|
 \le C\sqrt n\,d_\Lambda(x,y).
\]
Consequently $\sup_\Lambda c_2(\T_\Lambda)\asymp\sqrt n$.
\end{theorem}

Khot and Naor \cite{KN} proved the lower order $\sqrt n$ even for $L_1$. Haviv and Regev \cite{HR} obtained an upper bound of order $n\sqrt{\log(2n)}$. Agarwal, Regev and Tang \cite{ART} brought it down to $\sqrt{n\log(2n)}$ up to a constant. Theorem~\ref{th:main} removes the remaining logarithmic factor in distortion. The dimension estimate is an upper bound. We do not know whether $O(n)$ dimensions suffice for the same distortion.

We prove the lower bound both by a spectral test and by finite examples. We give a first proof of the upper bound in Chapter~\ref{ch:core} before addressing dimension. The only deep convex-geometric input in that proof is the published slicing theorem of Klartag and Lehec \cite{KL}. We use the optimal quadratic form of Letwin, Reis and Rothvoss \cite[Appendix A.1]{LRR} and give the argument for it in full. Neither their integer-search algorithm nor their covering theorem enters the Euclidean proof.

\section{Two scales of the problem}

Write $\tau(D)$ for the least covolume to the power of reciprocal rank of a nonzero sublattice of $D$. The central single-scale estimate is the existence of a random frequency $Z\in D^*$ with
\begin{equation}\label{eq:overview}
 \E ZZ^{\mathsf T}\preceq C I,\qquad
 0\le \E e^{2\pi i\ip{x}{Z}}\le e^{-4\pi^2\delta_D(x)^2}
\end{equation}
whenever $\tau(D)\ge1$. The first inequality controls infinitesimal displacements in \emph{every} direction. The second separates points up to distance one. Its proof squares a conditional characteristic function and uses Parseval on the torus of the dual lattice. This produces the whole frequency distribution without selecting a short basis.

To understand how this local statement can give the global result, first imagine a determinant-one lattice for which $\tau(D)=1$. Its covering radius is at most $C\sqrt n$. The character map associated with \eqref{eq:overview} has distances comparable to $\min(1,\delta_D)$, so it already gives the asserted distortion. A general lattice may have arbitrarily many orders of magnitude between its shortest vector and its covering radius. We remove a sublattice of minimum normalized covolume and continue on the orthogonal quotient. A loss in \emph{squared} distance is charged to the rank removed at that step. The total charge is $n$.

For the dimension estimate a separate problem arises. Even in dimension two a net at the scale of the shortest loop may be very large. The filtration supplies a linear change of coordinates in which all the quotient tori have bounded geometry at once. The original scales then enter a normalized secant only through a unit vector of block lengths. The nested small displacements share a single list of angular parameters. This leads to a net of cardinality at most $(Cn/\epsilon)^{Cn}$ uniformly in the original lattice.

\section{Normed tori}

For an origin-symmetric convex body $K$ with nonempty interior let $\|\cdot\|_K$ be its gauge. Give $\T_\Lambda$ the distance
\[
 d_{K,\Lambda}(x,y)=\min_{\lambda\in\Lambda}
             \|x-y-\lambda\|_K,\qquad
 D_q(K)=\sup_{\Lambda}c_q(\T_\Lambda,d_{K,\Lambda}).
\]
The supremum makes $D_q$ invariant under linear equivalence. Choose coordinates in which a uniform point of $K$ has covariance $I$, and put $R(K)=\max_{x\in K}|x|$ in these coordinates. We call this the isotropic outer radius. We leave the volume free.

\begin{theorem}[Normed tori]\label{th:overviewnorm}
Under Inputs~\ref{in:cover} and \ref{in:kls} below,
\[
 D_2(K)\le C R(K)
\]
with target dimension at most $Cn\log(2n)$. If the farthest points carry a probability measure of second moment $(R(K)^2/n)I$, then for each $1\le q<\infty$,
\[
 c R(K)/q\le D_q(K)\le C R(K).
\]
The lower bound is independent of both inputs. The moment hypothesis holds if the linear symmetry group acts irreducibly.
\end{theorem}

The two assumptions are isolated in Chapter~\ref{ch:cover}. The first is the fibre covering corollary of a December 2026 preprint \cite{LRR}. The second is the dimension-free Poincaré bound in \cite{BKL}. In Chapter~\ref{ch:examples} we show that for the following two families only the first is needed for the upper bounds. For each fixed $1\le q<\infty$, uniformly in $1\le p\le\infty$,
\begin{align}
 D_q(B_p^n)&\asymp_q n^{\max(1/2,1/p)},\label{eq:vecmain}\\
 D_q(B_{S_p}^{m\times m})&\asymp_q
        m^{\max(1,1/2+1/p)} .\label{eq:matmain}
\end{align}
The matrices are real and the Schatten norm is the $\ell_p$ norm of the singular values. The upper bounds for $p\le2$ in the vector case also follow directly from Theorem~\ref{th:main}. The proof for general $p$ uses smooth densities supported in a cube or a matrix operator-norm ball, with uniformly bounded directional Fisher information. Their covariance need not be exactly isotropic.

\section{Finite quotients}

Chapters~\ref{ch:finite}--\ref{ch:volume} compare two affine quantities obtained by measuring the volume of a parallelepiped relative to the volume of the unit ball. For $\Delta(K)$ we allow all linear sections and for $V(K)$ all linear quotients. In both cases the generating vectors must belong to the indicated ball. Theorem~\ref{th:volume} gives
\[
 c\Delta(K)/q\le D_q(K)\le C\log^{5/2}(2n)V(K),
 \qquad V(K)\le\Delta(K).
\]
Only the upper bound on $D_q(K)$ here assumes Input~\ref{in:cover}.

One finite subgroup can witness the lower bound of Theorem~\ref{th:overviewnorm} for all finite $q$. We give two approaches. A binary linear code yields a subgroup of exponent two. A different argument uses a random homomorphism to a cyclic group. In the latter argument we obtain a lower bound for every symmetric $K$ by choosing a well-spread set of generators in a linear section. For instance, without any symmetry beyond $K=-K$ we obtain $D_q(K)\gtrsim\sqrt n/q$. The constants in these lower estimates are numerical.

A second question fixes a finite quotient first. Take independent uniform $g_1,\ldots,g_n\in\Z/N\Z$, write $Q=N^{1/n}$, and set
\[
 d_p(x,y)=\min\left\{\|z\|_p:z\in\Z^n,\
                 \sum_i z_i g_i=x-y\right\}.
\]
On the event of generation this is a metric. In Chapter~\ref{ch:random} we prove, for $N\ge64^n$, simultaneously for all source exponents with probability at least $1-Ce^{-cn}$,
\begin{equation}\label{eq:cyclicintro}
 c_2(\Z/N\Z,d_p)\asymp
 n^{1/p}\min\{\sqrt n,Q\}^{(1-2/p)_+}.
\end{equation}
A single map realizes the upper estimates after scalar normalization. The proof distinguishes short integer vectors from short real vectors. This explains why the finite quotient can have much smaller distortion than its ambient torus.

Finally we consider word metrics on a finite Abelian group with a prescribed number of generators. A generator and its inverse count once. Let $r$ be the least size of a generating set, $d$ an allowable size and $N$ the order of the group. For $d\ge2r$ the largest Hilbert distortion is of order
\[
 \min\{d,\log(2N/d)\}.
\]
For powers of a cycle of any order $m\ge2$, including composite orders, we obtain for every allowable $d$ the sharper formula
\[
 \min\{d,\sqrt{d(1+(d-r)\log m)},\log(2m^r/d)\}
\]
up to universal constants. A key estimate is Theorem~\ref{th:clifford}, which gives an upper distortion bound for quotients of Hilbertian metrics by groups of $k$ constant-displacement isometries. This bound is $C\sqrt{\log(2k)}$. For the matching lower bound on powers of cycles we use a repeated code in the Lee metric. These finite results require no conditional normed covering statement.

\section{Related methods and scope}

The Fourier description of invariant squared distances is central to the semidefinite approach to a given torus of Heimendahl, L\"ucke, Vallentin and Zimmermann \cite{HLVZ}. We recall the averaging identity in Chapter~\ref{ch:freq}. Our use of the identity is constructive at the level of probability laws. We seek distributions of frequencies that work across a class of lattices. The filtration by dense sublattices belongs to the stable-lattice methods of \cite{RS,ART}. We make explicit the covolume identities we use. The strongly log-concave lifts studied by Letwin, Reis and Rothvoss \cite{Strong} have a stronger distributional requirement than the second moment needed here.

The reduction of dimension uses the random projection principle of Johnson and Lindenstrauss \cite{JL} and the normalized-secant viewpoint of manifold embedding theory \cite{BW,Dirksen}. The issue particular to this problem is uniformity over unbounded aspect ratios. For the discrete applications we build on Fourier lower bounds for cube quotients \cite{KN}, random Cayley graph estimates \cite{AR,HOT}, and Bourgain's finite metric embedding theorem \cite{Bourgain}. We include the probabilistic estimates for composite cyclic orders because characters of small order can otherwise give misleading union bounds.

Throughout, $c,C$ and their subscripted forms denote positive universal constants unless a dependence is indicated. Their values may change from line to line. We use natural logarithms except in binary entropy. All assertions about existence of maps concern distortion and target dimension. They do not supply a polynomial-time algorithm in a lattice basis.

\chapter{Covolumes and quotient lattices}\label{ch:lattice}

\section{Conventions}

For a lattice $D$ in a Euclidean space $V$ we always take the dual in its span, unless $D$ is specified to be full in a larger space. Thus, in the full case,
\[
 D^*=\{y\in V:\ip{y}{z}\in\Z\ \text{for every }z\in D\}.
\]
We write $\det D$ for the positive volume of a fundamental domain. For an arbitrary basis matrix $B$ with independent columns this is $\sqrt{\det(B^{\mathsf T}B)}$. In particular $\det D^*=1/\det D$. Write
\[
 \nu(D)=(\det D)^{1/\rk D},\qquad
 \tau(D)=\min_{0\ne A\subseteq D}\nu(A)
\]
for nonzero $D$, with the minimum over sublattices of any positive rank. We put $\det 0=1$ and do not use $\nu(0)$.

A sublattice $A$ of $D$ is primitive if $D\cap\spn A=A$. Its saturation is $D\cap\spn A$. Saturation divides the determinant by an integral index. For fixed rank $k$, wedges of $k$ independent lattice vectors form a subset of the nonzero elements of the discrete lattice $\bigwedge^k D$ in the exterior power of $\spn D$. The Euclidean length of a basis wedge is the covolume. Hence the minimum exists and a minimizer can be taken primitive. We will call $D$ stable if $\tau(D)=\det D=1$.

\begin{lemma}[Section and projection]\label{lem:section}
Let $A\subseteq D$ be primitive, $E=\spn A$ and $P$ the orthogonal projection onto $E^\perp$ inside $\spn D$. Then $PD$ is a full lattice of $E^\perp$, and
\[
 \det D=\det A\det(PD),\quad
 (PD)^*=D^*\cap E^\perp,\quad A^*=P_E D^*.
\]
For any sublattice $M\subseteq D$ one has
\[
 \det M\ge\det(M\cap E)\det(PM).
\]
\end{lemma}
\begin{proof}
The quotient $D/A$ is free Abelian because it is finitely generated and torsion-free. Lifting a basis and adjoining a basis of $A$ gives a basis of $D$. The projected lifts are independent, and perpendicular volumes give the determinant formula. Pairing with projected vectors gives the first dual identity. A functional integral on $A$ can be extended by zero on the chosen lifts, which gives the other identity.

To treat $M$, first split off $M\cap E$, primitive in $M$. The orthogonal projection in the determinant identity for that splitting removes only $\spn(M\cap E)$. Further projection off $E$ cannot increase the remaining volume. No rank is lost, by the exact sequence with quotient $PM$.
\end{proof}

Consequently a lower bound $u$ on both $\tau(A)$ and $\tau(PD)$ is also a lower bound for $\tau(D)$, ignoring zero spaces. The same is true for the dual bounds, with section and quotient interchanged. In particular an extension of stable lattices along this orthogonal splitting is stable, even when the original extension is sheared.

\section{Peeling off dense sublattices}

Let $V_1=\R^n$, $D_1=\Lambda$. Given $D_j\subset V_j$ choose a primitive $N_j$ with
\[
 k_j=\rk N_j,\qquad r_j=\nu(N_j)=\tau(D_j).
\]
Set $E_j=\spn N_j$, $V_{j+1}=V_j\ominus E_j$, and let $D_{j+1}$ be the orthogonal projection of $D_j$ onto $V_{j+1}$. Continue until $V_{s+1}=0$. With $P_j=P_{V_j}$ we have
\[
 \R^n=\bigoplus_{j=1}^s E_j,\quad
 V_j=\bigoplus_{i\ge j} E_i,\quad
 D_j=P_j\Lambda,\quad
 \sum_j k_j=n .
\]
No uniqueness of the chosen filtration is needed.

\begin{lemma}\label{lem:slope}
The scales $r_j$ are nondecreasing. Each $N_j/r_j$ and its dual are stable. In particular
\[
 \tau(N_j^*)=1/r_j .
\]
\end{lemma}
\begin{proof}
Lift any nonzero rank-$l$ sublattice $M$ of $D_{j+1}$ and adjoin $N_j$. The resulting determinant is $r_j^{k_j}\det M$, at least $r_j^{k_j+l}$ by minimality. Thus $\nu(M)\ge r_j$. The same minimality proves stability of $N_j/r_j$. For a stable lattice $A$, a primitive rank-$l$ sublattice of $A^*$ is dual to an orthogonal quotient of $A$ by Lemma~\ref{lem:section}. That quotient has determinant at most one because its kernel has determinant at least one. The whole dual has determinant one. This proves its stability.
\end{proof}

There are two normalizations we will use. Keeping all blocks, set $T|_{E_j}=r_j^{-1}\id$. Then
\[
 L_j=T D_j=P_j T\Lambda
\]
is stable. Indeed $L_j\cap E_j=N_j/r_j$ and its projection is $L_{j+1}$, so the assertion follows backwards from Lemma~\ref{lem:section}. In particular every nonzero vector in every $L_j$ has length at least one.

A second normalization groups together consecutive blocks with scales in a dyadic interval $[r,2r)$. Omit empty intervals and relabel the grouped spaces, lattices and ranks as $E_j,V_j,D_j,N_j,k_j$. The new $r_j$ is the left endpoint, so $r_{j+1}\ge 2r_j$. For clarity, $N_j$ is now $D_j\cap E_j$. Its successive sections in the original filtration are precisely the old blocks in the group. Indeed every lifted vector supported in the group has zero projection beyond it. Lemmas~\ref{lem:section} and \ref{lem:slope}, applied also to the dual filtration, give
\begin{equation}\label{eq:group}
 \tau(N_j)\ge r_j,\qquad
 \tau(N_j^*)\ge (2r_j)^{-1}.
\end{equation}
With $T$ now constant on each grouped block, the new $L_j=TD_j$ still satisfy $\tau(L_j)\ge1$. Their determinants need not equal one.

\section{Why scale changes require care}

Consider a basis $(1,0),(\theta,M)$ with $M>1$. The first block has scale one and the quotient has scale $M$. The normalized lattice has basis $(1,0),(\theta,1)$. Its second basis vector is not in general orthogonal to the first, even though the normalizing map is diagonal. Given a representative in the second coordinate modulo $M$, lifting it can change the first coordinate by a multiple of $\theta$. A proof that rounds each block independently would have no control of these shifts.

In the opposite extreme a single stable block can have large rank, even though its determinant looks innocuous. The Euclidean part of our argument will pay the rank once in a squared-distance estimate. For a general norm we instead use a section covering at the scale of the whole block. Grouping comparable scales prevents the number of such payments from appearing as a factor in the Lipschitz bound.

We will use normalized Haar probability on all compact tori. Its pushforward by a continuous surjective homomorphism is again Haar probability, by translation invariance and uniqueness. If $x$ is uniform modulo a lattice, then $x-v$ is uniform for each fixed $v$. In particular, subtracting an independent random vector from $x$ gives a class independent of that vector. This simple observation will be used twice in the construction of a frequency.

\chapter{Representatives of a uniform class}\label{ch:lift}

The nearest representative of a Haar point has a useful average squared norm. We need second moments in all directions at once. There is no reason for the ordinary Euclidean nearest representative to optimize this requirement. We first vary the quadratic form, and then use a mixture of sections to eliminate the dependence on direction.

\section{A quadratic maximization}

Fix a nonzero full lattice $D$ in an $m$-dimensional Euclidean space $V$, let $M=D^*$, and write $X=V/M$. For a positive semidefinite operator $Q$ put
\[
 f(Q)=\int_X\inf_{z\in M}\ip{Q(x-z)}{x-z}\,\dd x,\qquad
 F(D)=\max_{Q\succeq0,\ \Tr Q=1} f(Q).
\]
The inner infimum is independent of the representative $x$. Bounded measurable representatives exist, for instance in a half-open fundamental parallelepiped. For trace-one forms this gives a common integrable upper bound. Each inner infimum is upper semicontinuous in $Q$, being an infimum of linear functions. Reverse Fatou and compactness give attainment. Testing $I/m$ shows positivity.

We use the following consequence of the slicing theorem \cite{KL}. For a convex body $A$ in dimension $k$ with uniform covariance $s^2 I$,
\begin{equation}\label{eq:slice}
 s\le C_{\rm sl}\vol_k(A)^{1/k}.
\end{equation}
The reverse inequality with a universal constant follows by putting at least half the mass within distance $s\sqrt{2k}$ of the centroid. Indeed $\vol_k(\sqrt k B_2^k)\le (2\pi e)^{k/2}$ by integration of a Gaussian. We use the normalization in \eqref{eq:slice} also for proper Euclidean subspaces.

\begin{proposition}[Optimal form estimate]\label{prop:lrr}
With numerical constants,
\[
 c\,\tau(D)^{-2}\le F(D)\le C\,\tau(D)^{-2}.
\]
The range of a maximizing $Q$ is spanned by elements of $D$. In that range the Voronoi cell of the projected lattice of representatives for the restricted form has uniform covariance $F(D)I$ in the original Euclidean metric.
\end{proposition}

The range argument is due to Letwin, Reis and Rothvoss \cite[Appendix A.1, Lemma A.1]{LRR}. We supply details, including the treatment of a singular form.

\begin{proof}
Let $T=Q^{1/2}$ at a maximizer and $W=\operatorname{ran}T$. In $W$ the closure $G$ of $TM$ splits as $H\oplus G_0$ with $H$ a vector subspace and $G_0$ a discrete subgroup of its orthogonal complement. To see this, take a largest subspace $H$ contained in the closed additive group $G$. Subtracting projections into $H$ gives $G_0=G\cap H^\perp$. If nonzero elements of $G_0$ converged to zero, pass to a convergent subsequence of unit directions and take integer multiples converging to each real multiple of the limit. This would supply a new line in $G_0$.

The squared distance infimum for $Q$ is the squared distance of $Tx$ to $G$. This equals the squared distance of $P_{H^\perp}Tx$ to $G_0$. The projection of $TM$ is dense in $G_0$. Hence replacing $Q$ by $T P_{H^\perp}T$ preserves $f(Q)$. If $H$ is nonzero, the trace drops by $\|P_H T\|_{\rm HS}^2>0$. The new trace is positive since $f(Q)>0$. Rescaling to trace one contradicts maximality. Thus $TM$ is discrete, and $M_W=P_W M$ is a lattice in $W$, since $T$ restricts to an isomorphism there. Its dual is $D\cap W$ by the integral pairing. In particular the range is rational for $D$.

Let $k=\dim W$. Haar measure projects to the uniform probability modulo $M_W$. The quadratic form is now positive definite on $W$. Its cell
\[
 A=\{y\in W:\ip{Qy}{y}\le
           \ip{Q(y-z)}{y-z}\text{ for all }z\in M_W\}
\]
is convex, bounded and centrally symmetric. Indeed it is the linear inverse image under $T|_W$ of a Euclidean Voronoi cell. Translates tile except along boundaries of measure zero, and the nearest representative of a Haar point is uniform on $A$.

Perturb $Q|_W$ by a symmetric matrix $B$ on $W$. For all sufficiently small perturbations the form stays uniformly positive definite there. On a bounded set of representatives only finitely many lattice translates can minimize, by the common positive lower eigenvalue. Ties lie in finitely many hyperplanes. The difference quotients of the minimum are dominated by the maximum of finitely many absolute directional costs. Differentiation under the integral gives
\[
 \left.\frac{\dd}{\dd t} f(Q+tB)\right|_{t=0}
   =\Tr(B\cov(A)).
\]
Here $B$ is extended by zero and $\cov(A)$ is the covariance of a uniform point. The derivative is zero for every traceless $B$. Thus the covariance is scalar, also when $k=1$, and tracing against $Q$ identifies that scalar with $F(D)$. Now
\[
 \sqrt{F(D)}\le C_{\rm sl}(\det M_W)^{1/k}
    = C_{\rm sl}\nu(D\cap W)^{-1}
    \le C_{\rm sl}/\tau(D).
\]

For the reverse bound let $A_0\subset D$ be a primitive minimizer and $U$ its span of dimension $l$. Test $P_U/l$ in the integral. The projected lattice $P_U M$ has determinant $\tau(D)^{-l}$. Projection modulo this lattice shows that the probability of distance at most $a\sqrt l/\tau(D)$ is at most $(a\sqrt{2\pi e})^l$. Choose $a$ so this is at most $1/2$. The mean square divided by $l$ gives the asserted lower bound.
\end{proof}

A related directional test of Milman \cite{Milman} gives a sharp constant in rank one. If $Y$ is any square-integrable lift of Haar measure modulo $M$ and $0\ne v\in D$, then $\ip{Y}{v}$ is uniform modulo one. Indeed the corresponding character maps the torus onto the circle. For any real $a$,
\[
 \E(\ip{Y}{v}-a)^2\ge
 \E\dist(\ip{Y}{v}-a,\Z)^2
 =\int_{-1/2}^{1/2} t^2\dd t=1/12 .
\]
Taking $a$ to be the mean gives the directional variance bound. Equality holds for a centered interval in one dimension with $M=D=\Z$. The higher rank test in Proposition~\ref{prop:lrr} uses a whole projected lattice when a shortest vector alone gives a weaker estimate.

\section{One law for every direction}

A section of $V\to X$ will mean a bounded Borel map $S$ with $S(u)$ representing $u$. A random section below is chosen independently of the uniform class $U$. The second moment need not be centered.

\begin{theorem}[Minimax lift]\label{th:lift}
For every $\epsilon>0$ there is a random section chosen from at most $m(m+1)/2+1$ sections such that
\[
 \E S(U)S(U)^{\mathsf T}\preceq (1+\epsilon)F(D)I.
\]
Conversely the largest eigenvalue of the second moment of any square-integrable lift of $U$, even with additional randomness, is at least $F(D)$.
\end{theorem}
\begin{proof}
Write $A_S=\E S(U)S(U)^{\mathsf T}$ for a fixed section. For every trace-one $Q\succeq0$ we have $\Tr(QA_S)\ge f(Q)$, and the same holds for an arbitrary random lift by integration. Testing an optimizer proves the converse.

For the upper bound take $0<\alpha<1$ with $(1-\alpha)^{-1}<1+\epsilon$. A nearest-representative section for
$(1-\alpha)Q+\alpha I/m$ is bounded and measurable, by ordering the candidates to resolve ties. Its $Q$-cost is at most $F(D)/(1-\alpha)$. A fixed section has continuous cost as a function of $Q$. Thus there is an open neighborhood of $Q$ on which the chosen section has cost less than $(1+\epsilon)F(D)$. Take a finite subcover with corresponding sections $S_1,\ldots,S_l$.

Let $\mathcal A$ be the convex hull of the $A_{S_j}$ and put $b=(1+\epsilon)F(D)$. If $\mathcal A$ were disjoint from the closed convex set $\{B:B\preceq bI\}$, strict separation of a compact convex set and a disjoint closed convex set would give a nonzero symmetric $Q$ with
\[
 \min_{A\in\mathcal A}\Tr(QA)>
 \sup_{B\preceq bI}\Tr(QB).
\]
Finiteness of the supremum forces $Q\succeq0$ by testing $B=bI-tvv^{\mathsf T}$. Normalize its trace to one. The right side is $b$, contradicting the subcover. A point of intersection is therefore the moment of a mixture with the required bound. In the space of symmetric matrices an affine dependence among more than $m(m+1)/2+1$ points lets one change their weights, preserving the barycenter, until a weight vanishes. Iteration proves the cardinality assertion.
\end{proof}

\begin{corollary}[Stable Euclidean covering]\label{cor:cov}
If $A$ is a full lattice of rank $k$, then its Euclidean covering radius satisfies
\[
 \rho(A):=\sup_x\delta_A(x)\le C\sqrt k/\tau(A^*).
\]
\end{corollary}
\begin{proof}
Apply the lift theorem with $D=A^*$ and $\epsilon=1$. Taking the trace gives a bound $Ck/\tau(A^*)^2$ for the mean squared distance of a Haar point modulo $A$ to zero. For any fixed class $x$, the triangle inequality through an independent uniform class $u$ gives
\[
 \delta_A(x)\le \E\delta_A(u)+\E\delta_A(x-u)
             \le2(\E\delta_A(u)^2)^{1/2}.
\]
\end{proof}

The trace costs a factor of dimension here. For Fourier frequencies we retain the directional bound of Theorem~\ref{th:lift}.

\chapter{Frequencies from two lifts}\label{ch:freq}

\section{The averaging identity}

There is a useful way to see why a probability distribution on a dual lattice should enter an embedding problem. Write $X_D=V/D$ and $e_z(x)=\exp(2\pi i\ip{z}{x})$ for $z\in D^*$. If $f:X_D\to\cH$ is continuous, consider
\[
 g(x)(u)=f(u+x)\quad\text{in }L_2(X_D,\cH).
\]
Translation invariance of the metric shows that any two distortion inequalities for $f$ pass to $g$ with the same constants. Moreover
\begin{equation}\label{eq:avg}
 \|g(x)-g(0)\|^2
  =\sum_{z\in D^*} a_z|e_z(x)-1|^2,\qquad
 a_z=\|\widehat f(z)\|^2 .
\end{equation}
Here one takes Fourier coefficients in the complexification. The image of $f$ spans a separable space, so scalar Parseval followed by summation over an orthonormal basis proves the assertion. For the underlying Fourier theory see \cite{Rudin}. Conversely every summable nonnegative family $a_z$ gives such distances by taking the coordinates $\sqrt{a_z}e_z$.

If $f$ is $L$-Lipschitz for the Euclidean quotient distance, apply \eqref{eq:avg} to $tv$, divide by $t^2$, and let $t$ decrease to zero. Fatou's lemma gives
\begin{equation}\label{eq:momentneed}
 4\pi^2\sum_z a_z\ip{z}{v}^2\le L^2|v|^2 .
\end{equation}
Conversely this inequality gives the global Lipschitz estimate for the character map. One uses a shortest representative of a difference and $|e^{it}-1|\le |t|$. Thus the upper constraint is a second moment constraint. The lower constraint concerns an entire characteristic function. This is the part for which we exploit the lifts. Compare the optimization formulation in \cite{HLVZ}.

\section{A distribution with separation}

\begin{theorem}[One scale]\label{th:freq}
Suppose $\tau(D)\ge1$. There is a symmetric probability law on $D^*$ such that for $Z$ with this law
\begin{align}
 \E ZZ^{\mathsf T}&\preceq C I,\label{eq:moment}\\
 0\le \E e_Z(x)&\le\exp(-4\pi^2\delta_D(x)^2)
                      \quad(x\in V).\label{eq:gauss}
\end{align}
In particular there is a Hilbert map $h_D$ whose distances are bounded above and below by universal positive multiples of $\min\{1,\delta_D(x-y)\}$.
\end{theorem}
\begin{proof}
Let $M=D^*$ and $X=V/M$. Choose $S$ as in Theorem~\ref{th:lift} with tolerance one and let $G$ be an independent standard Gaussian on $V$. For a class $u\in X$ write
\[
 Y(u)=G+S(u-G).
\]
The subtraction in the argument of $S$ takes place in $X$. The sum outside it takes place in $V$. Thus $Y(u)$ represents $u$. Take fresh independent randomness to form $Y'(u)$. Finally choose $U$ uniform on $X$ independently and put
\[
 Z=Y(U)-Y'(U).
\]
Then $Z$ belongs to $M$ and its conditional law given $U$ is symmetric. The class $U-G$ is uniform independently of $G$ and $S$. The second moment of $Y(U)$ is therefore $I+\E S(U)S(U)^{\mathsf T}$. Twice this matrix dominates the second moment of $Z$, by conditioning on $U$ and subtracting the conditional mean in the variance. This proves \eqref{eq:moment}.

For a fixed $x\in V$ the bounded measurable function
\[
 a_x(u)=\E_S\exp(2\pi i\ip{x}{S(u)})
\]
on $X$ has $L_2$ norm at most one. We emphasize that $x$ need not define a character of $X$. The choice of representative defines $a_x$. Conditional independence gives
\[
 \E e_Z(x)=\int_X\left|\E_G
      \exp(2\pi i\ip{x}{G})a_x(u-G)\right|^2\dd u .
\]
The complex conjugate comes from the minus sign in the difference of the two lifts. For $v\in D$, the $v$-th Fourier coefficient of the function inside the modulus is
\[
 \widehat a_x(v)\,\E\exp(2\pi i\ip{x-v}{G})
    =\widehat a_x(v)\exp(-2\pi^2|x-v|^2).
\]
This follows by Fubini and translation, with no pointwise expansion of $a_x$. Parseval now gives
\[
 \E e_Z(x)=\sum_{v\in D}|\widehat a_x(v)|^2
                \exp(-4\pi^2|x-v|^2).
\]
The sum of the weights is at most one. Every exponential is at most the right side of \eqref{eq:gauss}.

Take $h_D(x)=e_Z(x)$ in complex $L_2$ viewed as a real space. Its squared distance from $h_D(0)$ is $2(1-\E e_Z(x))$. This is at least
\[
 2(1-e^{-4\pi^2})\min(1,\delta_D(x)^2)
\]
by concavity on the unit interval and monotonicity thereafter. The diameter is at most two, and \eqref{eq:moment} gives the remaining Lipschitz bound by \eqref{eq:momentneed}. All these distances are translation invariant.
\end{proof}

\section{Choice of smoothing and change of scale}

The calculation explains the roles of the two independent choices. Suppose the Gaussian is replaced by a centered vector $W$ with finite second moment and characteristic function $\varphi(\xi)=\E e^{2\pi i\ip{\xi}{W}}$. Exactly the same computation bounds the characteristic function of the resulting difference by
\[
 \sup_{v\in D}|\varphi(x-v)|^2 .
\]
An atom at zero alone for $W$ gives no decay by this argument. A Gaussian gives the required uniform gap at every fixed positive distance. Averaging two independent Haar classes instead of two lifts of the same class would destroy membership of the difference in the dual lattice.

For $0<r\le\tau(D)$ use
\[
 h_{D,r}(x)=r h_{D/r}(x/r).
\]
Here $(D/r)^*=rD^*$, so the resulting frequencies in the variable $x$ still lie in $D^*$. We have proved
\begin{equation}\label{eq:scale}
 c\min(r,\delta_D(x-y))\le
 \|h_{D,r}(x)-h_{D,r}(y)\|
 \le C\min(r,\delta_D(x-y)).
\end{equation}
There is no dimension factor on either side. A single such map has bounded image even when the covering radius of $D$ tends to infinity. To obtain estimates on the whole torus we next exploit the metric drop in successive quotients.

\chapter{The sharp distortion order}\label{ch:core}

\section{Charging the drop to the rank}

Use the ungrouped filtration of Chapter~\ref{ch:lattice}. Let $s$ be its length. For $x\in V_1$ put $x_j=P_jx$ and $\delta_j=\delta_{D_j}(x_j)$, with $\delta_{s+1}=0$. Since the projection sends $D_j$ onto $D_{j+1}$, the distances are nonincreasing. A useful reverse inequality keeps a record of the part lost.

\begin{lemma}\label{lem:drop}
For each $j$,
\[
 0\le\delta_j^2-\delta_{j+1}^2
   \le\min\{\delta_j^2,\rho(N_j)^2\}
   \le C k_j\min\{\delta_j^2,r_j^2\}.
\]
\end{lemma}
\begin{proof}
Choose a nearest lattice point to $x_{j+1}$ and lift it to a point $v$ of $D_j$. The projection of $x_j-v$ onto $V_{j+1}$ has length $\delta_{j+1}$. Translate by a point of $N_j$ to reduce its remaining component to length at most $\rho(N_j)$. The two components are orthogonal. The last inequality follows from $\tau(N_j^*)=1/r_j$ and Corollary~\ref{cor:cov}.
\end{proof}

For the direct sum
\[
 H(x)=\bigoplus_{j=1}^s\sqrt{k_j}\,h_{D_j,r_j}(P_jx)
\]
every summand is $\Lambda$-periodic. By \eqref{eq:scale} and the lemma,
\begin{align*}
 \|H(x)-H(0)\|^2
  &\ge c\sum_j(\delta_j^2-\delta_{j+1}^2)
   =c\delta_\Lambda(x)^2,\\
 \|H(x)-H(0)\|^2
  &\le C\sum_j k_j\delta_j^2
   \le Cn\delta_\Lambda(x)^2 .
\end{align*}
Translation invariance gives the same inequalities for every pair. The ranks enter even on blocks whose scale occurs repeatedly. Charging the dimension of the entire remaining quotient at each step could cost a sum of order $n^2$.

This already yields a finite dimensional smooth embedding without any dimension estimate. Indeed, the law in each term of $H$ is countable. Let $Z_j$ be the frequency for $D_j/r_j$. For a finite retained set $F_j$ the discarded squared distance is at most
\[
 4\pi^2 k_j\,\delta_\Lambda(x)^2
       \E |Z_j|^2\one_{\{Z_j\notin F_j\}}.
\]
This follows by lifting a shortest representative before projecting it and canceling the scale in the phase. The trace in \eqref{eq:moment} is finite. Choose each set to make the sum of these bounds smaller than half the lower estimate. This argument controls pairs at arbitrarily small separation, for which an absolute error estimate would be inadequate.

\section{A refinement for particular lattices}

The same proof admits varying weights. Set
\[
 b_j=\max\{1,\rho(N_j)/r_j\}.
\]
In the preceding direct sum replace $\sqrt{k_j}$ by $b_j$. The first inequality of Lemma~\ref{lem:drop} gives distortion at most $C(\sum_j b_j^2)^{1/2}$. A different refinement uses products. For orthogonal summands $\Lambda=A_1\oplus\cdots\oplus A_t$,
\[
 c_2(\T_\Lambda)=\max_i c_2(\T_{A_i}).
\]
Each factor occurs isometrically by fixing the other coordinates. Conversely, normalize the lower Lipschitz constant to one in maps on the factors and take their Hilbert sum. Pass to the infimum. For a rectangular lattice with periods $l_i$ the coordinates
\[
 \frac{l_i}{2\pi}(\cos(2\pi x_i/l_i),\sin(2\pi x_i/l_i))
\]
give distortion at most $\pi/2$ by the chord inequalities. In particular the worst-case dependence on dimension does not describe the behavior of all stable lattices.

\section{A lower bound from the first frequency}

We give details of the Hilbert lower bound to compare the two sides of the problem. The method is the spectral obstruction of Khot and Naor \cite{KN}. Put $\lambda_1(A)=\min_{0\ne v\in A}|v|$ and let $U$ denote a uniform class modulo $\Lambda$.

\begin{proposition}\label{prop:gap}
For every full lattice,
\[
 c_2(\T_\Lambda)^2\ge
 \frac{2\pi^2\lambda_1(\Lambda^*)^2}{n}\,
              \E\delta_\Lambda(U)^2 .
\]
\end{proposition}
\begin{proof}
Take a noncontracting $L$-Lipschitz map. With the notation of \eqref{eq:avg}, integration gives
\[
 \E\delta_\Lambda(U)^2\le 2\sum_{z\ne0} a_z
 \le\frac{2}{\lambda_1(\Lambda^*)^2}
                    \sum_z a_z|z|^2 .
\]
Sum \eqref{eq:momentneed} over an orthonormal basis to bound the last sum by $nL^2/(4\pi^2)$.
\end{proof}

For determinant one, $\PP\{\delta_\Lambda(U)\le t\}\le\vol(t B_2^n)$ by projecting the ball. Since $\vol(B_2^n)^{1/n}\le C/\sqrt n$ by the Gaussian integral, $\E\delta_\Lambda(U)^2\ge cn$. We recall an elementary way to arrange $\lambda_1(\Lambda^*)\ge c\sqrt n$. For $n\ge2$ choose a sufficiently large prime $p$ and a uniform line $\ell\subset\F_p^n$. Put
\[
 t=p^{1-1/n},\qquad A=t^{-1}\{z\in\Z^n:z\bmod p\in\ell\}.
\]
The index before scaling is $p^{n-1}$, so $\det A=1$. Choose $p$ so large that $a\sqrt n\,t<p$ for a small fixed $a>0$. For a nonzero integer vector of length at most $a\sqrt n\,t$ the probability of inclusion before scaling is $(p-1)/(p^n-1)\le t^{-n}$. Surrounding the integer vectors by disjoint unit cubes bounds their number by
\[
 \vol(B_2^n)\big(\sqrt n(at+1/2)\big)^n .
\]
The expected number of short nonzero vectors is at most $[C(a+1/(2t))]^n<1$ for small $a$ and then large $p$. Take $\Lambda=A^*$ for a successful choice. Dimension one follows from $c_2\ge1$. This proves the lower side of Theorem~\ref{th:main}.

The same trace test gives a useful necessary condition for an embedding of a normed quotient. If $X$ has any law on $K$ with $\E XX^{\mathsf T}=\beta^2 I$, integrate the directional derivative bound over that law. The right hand side is at most $L^2$, since $\|X\|_K\le1$. For the same Euclidean dual and the normed quotient distance this yields
\[
 c_2(\T_\Lambda,d_{K,\Lambda})^2
 \ge 2\pi^2\beta^2\lambda_1(\Lambda^*)^2
                      \E d_{K,\Lambda}(U,0)^2 .
\]
In covariance-one coordinates the Euclidean second moment gives $\vol(K)^{1/n}\le C$ by Markov's inequality and the volume of a Euclidean ball. Thus the last expected squared distance is bounded below by a constant for determinant one. A law on the farthest points as in Theorem~\ref{th:overviewnorm} gives the asserted Hilbert lower bound directly. In later chapters we obtain a finite counterpart that works for other exponents too.

\chapter{A common normalization}\label{ch:normal}

We turn to the number of real coordinates. First we discretize Theorem~\ref{th:freq} for lattices whose shortest vector and covering radius are in the appropriate range. We then change the actual map used to sum the scales. The new map will allow a single estimate on all its secants.

\section{Sampling frequencies}

\begin{lemma}\label{lem:samples}
Let $A$ have rank $d\ge1$, $\tau(A)\ge1$ and $\rho(A)\le C_0\sqrt d$. There is a smooth periodic map $h$ into real dimension at most $C d\log(2d)$ satisfying
\begin{align}
 c\min(1,\delta_A(x-y))&\le |h(x)-h(y)|\nonumber\\
   &\le C\min(1,\delta_A(x-y)),\label{eq:unit}\\
 \|\mathrm dh\|_{\rm op}&\le C,\qquad
 \|\mathrm d^2h\|_{\rm op}\le C\sqrt d.\label{eq:smooth}
\end{align}
The constants may depend on $C_0$. The second derivative norm is the supremum over pairs of unit input vectors.
\end{lemma}
\begin{proof}
Take $Z$ from Theorem~\ref{th:freq} and replace it by zero on $|Z|>A_0\sqrt d$, writing $W$ for the result. The cost in expected squared chord is at most $4\PP\{Z\ne W\}\le C/A_0^2$ by the trace estimate. Choose a numerical $A_0$ large enough that
\[
 \E|e_W(x)-1|^2\ge a>0
 \qquad\text{whenever }\delta_A(x)\ge 1/8.
\]
This change preserves the upper moment bound. Draw $M$ independent copies $W_i$ and set
\[
 h(x)=M^{-1/2}(e_{W_i}(x))_{i=1}^M.
\]
We use the upper tail matrix Chernoff inequality \cite[Corollary 5.2]{Tropp}. For independent positive semidefinite matrices bounded by $R I$ and with the sum of expectations bounded by $\mu I$, the probability that the sum has norm at least $2\mu$ is at most $d(e/4)^{\mu/R}$. This formulation follows by using the upper bound $\mu$ in the exponential moment estimate. Here $R=A_0^2d$ and we can take $\mu=C M$. Thus with probability at least $3/4$ for $M\ge C' d\log(2d)$,
\[
 M^{-1}\sum_i W_iW_i^{\mathsf T}\preceq 2 C I .
\]
On this event $h$ has Lipschitz constant at most a fixed $L$ by the moment calculation. Furthermore for unit vectors $u,v$,
\[
 |\mathrm d^2h(x)[u,v]|^2
 =\frac{(2\pi)^4}{M}\sum_i
   \ip{W_i}{u}^2\ip{W_i}{v}^2
 \le (2\pi)^4 A_0^2 d\,(2C).
\]
Keeping one factor inside the average improves on the bound obtained from the largest frequency alone.

Take a net of fixed radius $\eta<\sqrt{a/2}/(2L)$ on the set $\delta_A(x)\ge1/8$, with centers in that set. A separated family lifts to separated shortest representatives in the ball of radius $C_0\sqrt d$. Comparing volumes of balls of radius $\eta/2$ bounds its size by $(1+2C_0\sqrt d/\eta)^d$. At a fixed center the squared chord of $h$ is an average of independent variables in $[0,4]$ with means at least $a$. Hoeffding's inequality \cite{Hoeffding} bounds the probability of falling below $a/2$ by $\exp(-cM)$. A union bound with a larger $C'$ gives success at all centers with probability at least $3/4$. Fix a realization with both properties. Lipschitz continuity gives a positive lower chord bound on the entire set.

If $0<\delta_A(x)<1/8$, choose its shortest representative $v$ and the first positive integer $l$ with $l|v|\ge1/8$. Then $l|v|<1/4$ and $\delta_A(lx)=l|v|$ since $\lambda_1(A)\ge1$. Translation invariance of the chord distances and the triangle inequality imply
\[
 l\,|h(x)-h(0)|\ge |h(lx)-h(0)|\ge c.
\]
Since $l<1/(4|v|)$ this gives the desired linear lower bound. The case of zero distance is automatic. Use $M=\lceil C'd\log(2d)\rceil$ and realify the complex coordinates.
\end{proof}

\begin{proposition}[Cost of the truncation]\label{prop:pack}
For any determinant-one lattice in dimension $d$, a Euclidean embedding with distortion at most a fixed $D$ of the metric $\min(1,\delta_A(x-y))$ needs $\Omega_D(d\log(2d))$ coordinates.
\end{proposition}
\begin{proof}
A maximal $1/2$-separated set covers by balls of radius $1/2$. Their Haar volumes are at most $(C/\sqrt d)^d$. The image, after normalizing to be noncontracting, has diameter at most $D$ and separation at least $1/2$. Packing disjoint radius-$1/4$ balls in a ball of radius $D+1/4$ in dimension $m$ gives
\[
 (\sqrt d/C)^d\le(4D+1)^m.
\]
This proves the claim in sufficiently large dimension. For the bounded remaining dimensions use $m\ge1$.
\end{proof}

Thus the dimension in Lemma~\ref{lem:samples} is sharp for stable lattices at constant distortion of the truncated metric. This argument gives no such logarithm for the original problem where both diameter and allowed distortion can grow.

\section{Representatives chosen from the last quotient}

Use the ungrouped $L_j=TD_j$ and for each choose a map $h_j$ from Lemma~\ref{lem:samples}. The covering assumption follows from stability, dual stability and Corollary~\ref{cor:cov}. Consider
\begin{equation}\label{eq:phi}
 \Phi(x)=\bigoplus_{j=1}^s
     \sqrt{k_j}\,r_j h_j(P_jTx).
\end{equation}
This is well defined on $\T_\Lambda$, since $P_jT\Lambda=L_j$. Also $\|P_jT\|_{\rm op}=1/r_j$ by monotonicity of the scales. Consequently the Lipschitz constant is at most $C\sqrt n$. The dimensions before any final projection sum to $O(n^2\log(2n))$.

To prove noncontraction up to a constant write
\[
 z=T(x-y),\qquad b_j=\delta_{L_j}(P_jz).
\]
These numbers are nonincreasing. Construct a representative $v_j$ of $P_jz$ modulo $L_j$ backwards from $v_{s+1}=0$, requiring $P_{j+1}v_j=v_{j+1}$. If $b_j<1/4$ take a shortest representative. Its projection has length less than $1/4$ and is therefore the unique shortest representative, since two distinct representatives differ by a vector of length at least one. The next step has already selected precisely this vector.

If $b_j\ge1/4$, lift the prescribed representative, possible because $P_{j+1}L_j=L_{j+1}$. Translate in $N_j/r_j$ to reduce the $E_j$ component to length at most $C\sqrt{k_j}$ using Corollary~\ref{cor:cov}. In both cases
\[
 |P_{E_j}v_j|^2\le C k_j\min(1,b_j^2).
\]
The vector $T^{-1}v_1$ now represents $x-y$. Compatibility makes its $j$-th component exactly $r_j P_{E_j}v_j$. Therefore
\begin{align*}
 \delta_\Lambda(x-y)^2
 &\le\sum_j r_j^2 |P_{E_j}v_j|^2\\
 &\le C\sum_j k_j r_j^2\min(1,b_j^2)
 \le C'|\Phi(x)-\Phi(y)|^2 .
\end{align*}

This is the reason for choosing the representatives backwards. A good representative in a given quotient can be imposed on every larger space by lifting, and its cost is then charged only once. The same normalized variables $z$ and $b_j$ will control the directions of differences, even when a single $r_j$ dominates all others.

\chapter{A uniform bound for secants}\label{ch:secant}

\section{Separating directions from lengths}

We prove a slightly more general dimension statement. Keep nested orthogonal spaces $V_j=E_j\oplus V_{j+1}$, with projections $P_j$, and full lattices $L_j=P_jL_1$ with minimum at least one. Assume $\rho(L_1)\le C_0\sqrt n$ and use periodic maps $h_j$ satisfying \eqref{eq:unit} and \eqref{eq:smooth} with uniform constants. In particular $\|\mathrm d^2 h_j\|_{\rm op}\le B=C_1\sqrt n$, where $C_1\ge1$. For positive weights $\alpha_j$ put
\[
 F(a)=\bigoplus_j\alpha_j h_j(P_ja).
\]
Write $\mathcal S$ for all unit vectors of the form
\[
 (F(a+z)-F(a))/|F(a+z)-F(a)|
\]
for nonzero differences. A net is in Euclidean distance. The ambient dimension of the direct sum is finite.

\begin{lemma}\label{lem:net}
For $0<\epsilon<1/10$ the set $\mathcal S$ has an $\epsilon$-net of unit vectors with size at most
\[
 (C n/\epsilon)^{C n}.
\]
The same net works for the union over all positive weights.
\end{lemma}
\begin{proof}
Write a secant as $(t_j u'_j)_j$ with $t_j\ge0$, $\sum t_j^2=1$, and $u'_j$ a unit direction in the $j$-th target. Use a fixed direction when $t_j=0$. A sphere net of mesh $\epsilon/4$ for the coefficients costs at most $(1+8/\epsilon)^s$ points by the disjoint ball estimate. Approximating each relevant direction within $\epsilon/2$ gives combined error at most $3\epsilon/4$ by orthogonality and the triangle inequality. The weights enter only through the coefficients.

The directions before normalization come from
\[
 d_j=h_j(P_j(a+z))-h_j(P_j a).
\]
Choose $a,z$ separately as shortest representatives modulo $L_1$, so both lie in a ball of radius $C_0\sqrt n$. Write $b_j=\delta_{L_j}(P_j z)$ and put
\[
 \gamma=c_1\epsilon/B,\qquad
 \xi=c_2\epsilon\gamma
\]
for sufficiently small constants $c_1,c_2$. The indices with $b_j\ge\gamma$ form an initial segment. Record its length. Use nets of mesh $\xi$ for $a,z$ in the ball. In this segment the approximate differences have error at most $3C\xi$ and the true lengths are at least $c\gamma$. For nonzero vectors the inequality
\begin{equation}\label{eq:normalize}
 \left|\frac{u}{|u|}-\frac{v}{|v|}\right|
 \le \frac{2|u-v|}{|u|}
\end{equation}
follows by adding and subtracting $v/|u|$. Taking $c_2$ small ensures that approximations are nonzero and the direction error is within the required bound.

If the remaining segment starts at $l$, choose a shortest representative $w$ of $P_lz$ modulo $L_l$. Now $|w|<\gamma<1/4$, so each $P_jw$ for $j\ge l$ is shortest by the minimum assumption. Its nonzero projections form a consecutive list $l,\ldots,b$, possibly empty. Record the endpoint. For the nonempty list put
\[
 u_j=P_jw/|P_jw|.
\]
Taylor's theorem gives
\[
 \left|\frac{d_j}{|P_jw|}-\mathrm dh_j(P_j a)u_j\right|
 \le B\gamma/2.
\]
The vector on the left before subtraction has length at least $c$ by \eqref{eq:unit}. Replacing $a$ by its net point adds at most $B\xi$ to the error. It remains to approximate all $u_j$ to within $c_3\epsilon$ at once. This adds at most $Cc_3\epsilon$ and so suffices by \eqref{eq:normalize}.

The directions $u_j$ are linked. We have $u_b\in E_b$ and for $j<b$,
\[
 u_j=\cos\theta_j\,e_j+\sin\theta_j\,u_{j+1},
 \quad e_j\in E_j,\quad |e_j|=1,\quad
 0\le\theta_j\le\pi/2 .
\]
If the $E_j$ component vanishes take any such $e_j$. Use nets of mesh $c_4\epsilon/n$ for each $e_j$, for $u_b$ in $E_b$ and for the angles. The approximate recursion still gives unit vectors. Each step increases the error by at most three times the mesh, since the coefficient of the next error is at most one. Thus $c_4$ can be chosen in terms of $c_3$. The dimensions of the spaces containing the new unit vectors sum to at most $n$ and there are at most $n$ angles.

There are at most $(s+1)^2$ choices of endpoints. The two ball nets cost at most $(1+2C_0\sqrt n/\xi)^{2n}$. The angular data and the coefficients cost at most $(C n/\epsilon)^{3n}$. Since $\xi$ is a fixed multiple of $\epsilon^2/\sqrt n$, multiplication gives the claim. For inconsistent net data one can discard candidates whose normalizations fail. The approximants used for actual secants always have the required nonzero denominators.
\end{proof}

\section{Projection with a prescribed relative error}

For completeness we prove the projection step using a sequence of successively finer nets. For a general theory see \cite{Dirksen}. It is useful here that the dimension for a fixed relative error depends on the entropy of $\mathcal S$, even if some of the individual maps were constructed using many coordinates.

\begin{proposition}\label{prop:project}
For $0<\epsilon,\eta<1/2$ a matrix $G$ with independent normal entries of variance $1/m$ and mean zero preserves squared lengths of all unit vectors in $\mathcal S$ within additive $\epsilon$ with probability at least $1-\eta$ provided
\[
 m\ge C\epsilon^{-2}\big(n\log(2n)+\log(1/\eta)\big).
\]
\end{proposition}
\begin{proof}
Write $H(u,v)=\ip{Gu}{Gv}-\ip{u}{v}$. For fixed $u,v$ and $t\ge1$,
\begin{equation}\label{eq:tail}
 |H(u,v)|\le C|u|\,|v|(\sqrt{t/m}+t/m)
\end{equation}
except on a set of probability at most $4e^{-t}$. For a fixed unit vector $x$, the variable $m|Gx|^2$ is a sum of $m$ independent squares of standard normals. Its centered exponential moment equals $e^{-m\lambda}(1-2\lambda)^{-m/2}$ for $\lambda<1/2$. For $|\lambda|\le1/4$ this is at most $\exp(Cm\lambda^2)$. The exponential Markov bound, choosing $|\lambda|$ a small multiple of $\min(1,\sqrt{t/m})$, gives the quadratic case. Apply it to the sum and difference of $u/|u|$ and $v/|v|$ and polarize. Zero arguments are trivial.

Take nets $\mathcal N_i$ of mesh $2^{-i-4}$ for $i\ge0$ as in Lemma~\ref{lem:net}. Their log cardinalities are bounded by $C n(\log(2n)+i)$. For each adjacent pair of nets apply \eqref{eq:tail} with arguments $u-v,u+v$ for every pair $u,v$ from those nets. Include $H(u,u)$ at level zero. Use
\[
 t_i=C'\big(n(\log(2n)+i)+\log(1/\eta)\big).
\]
For $C'$ sufficiently large the union of exceptional sets has probability at most $\eta$, by summing a geometric series.

For each $x\in\mathcal S$ choose successive approximants $x_i$. We have $|x_i-x_{i-1}|\le 3\cdot2^{-i-4}$ and $|x_i+x_{i-1}|\le2$. The increment of $H(x_i,x_i)$ is precisely $H(x_i-x_{i-1},x_i+x_{i-1})$. By continuity and telescoping,
\[
 |H(x,x)|\le C\sum_{i\ge0}2^{-i}
           (\sqrt{t_i/m}+t_i/m)
 \le C'(\sqrt{t_0/m}+t_0/m).
\]
The dimension in the statement with an adequate constant gives the conclusion.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:main}]
Use $a=Tx$ and $\alpha_j=\sqrt{k_j}r_j$ so that $F(Tx)=\Phi(x)$. Take a successful projection with $\epsilon=\eta=1/4$. Its composition with \eqref{eq:phi} preserves both Lipschitz inequalities up to numerical constants, including the lower bound for arbitrarily close points. The maps are finite sums of smooth characters followed by a linear map. Rescale to make the lower constant one. Proposition~\ref{prop:gap} and the lattice construction in Chapter~\ref{ch:core} give sharpness.
\end{proof}

The statement concerning all weights in Lemma~\ref{lem:net} has a consequence for families. Fix the normalized lattice and projections, then vary the ordered scales in the inverse change of coordinates. The same finite collection of character maps and the same projection can be used throughout that family. No continuity of the filtration as a function of an arbitrary lattice is needed.

\chapter{Section coverings and their hypotheses}\label{ch:cover}

\section{Two external inputs}

All results through Chapter~\ref{ch:secant} use the published slicing theorem and the arguments given here. For the upper bounds in general norms we now separate two further inputs from the rest of the proof. We use the following centered special case of the fibre theorem in the preprint of Letwin, Reis and Rothvoss \cite[Corollary 4.2]{LRR}. Their notation $\mu$ is the covering radius in the indicated body.

\begin{assumption}[Fibre covering]\label{in:cover}
Let $K$ be a symmetric convex body in a Euclidean space $V$. Suppose $p$ is a smooth probability density supported in $K$, with mean zero. Let $E$ be a nonzero subspace and $\Gamma$ a full lattice in $E$. If
\[
 \int_{\{p>0\}}\frac{|\partial_v p|^2}{p}\le I_0|v|^2
 \quad(v\in E),
\]
then
\[
 E=\Gamma+\frac{\sqrt{I_0}}{\tau(\Gamma^*)}(K\cap E).
\]
\end{assumption}

The specialization uses $V=E^\perp\oplus E$. The mean of the first coordinate is zero, so the fibre is the central section. Translating or rescaling the fibre separately for different subspaces would affect the argument below. In particular an estimate for the projection of $K$ onto $E$ in place of $K\cap E$ is insufficient.

For a centered uniform random vector $X$ on $K$ write $P(K)$ for the best constant in
\begin{equation}\label{eq:poin}
 \Var f(X)\le P(K)\,\E|\nabla f(X)|^2
\end{equation}
for smooth real functions. The second input is the following consequence of the preprint \cite{BKL} on the Kannan--Lov\'asz--Simonovits problem \cite{KLS}.

\begin{assumption}[Uniform Poincar\'e bound]\label{in:kls}
If $\cov(X)=I$ then $P(K)\le C$ for an absolute $C$.
\end{assumption}

We treat both statements as hypotheses. In particular the proof of Proposition~\ref{prop:lrr} used a specific argument from the appendix of \cite{LRR}, reproduced in full, without assuming Input~\ref{in:cover}. In Section 6 of \cite{LRR} the authors credit work on Fujita's freeness conjecture \cite{Fujita} and notes of J. Fu for their minimization and variation method. The dependency here is on the fibre conclusion alone. Neither the algebro-geometric conjecture nor an integer programming algorithm is invoked.

\section{Obtaining a supported density}

The following calculation specializes the integration by parts and smoothing method of \cite[Lemma 4.3 and Corollary 4.4]{LRR}. We give it to specify exactly where $P(K)$ enters. It also lets us use a body-dependent Poincar\'e bound.

\begin{lemma}\label{lem:smoothing}
Let $\cov(X)=I$ and suppose \eqref{eq:poin} holds with constant $P<\infty$. The infimum $J$ over smooth centered probability densities $p$ supported in $K$ of
\[
 J(p)=\sup_{|v|=1}\int_{\{p>0\}}\frac{|\partial_v p|^2}{p}
\]
satisfies $J\le16P$.
\end{lemma}
\begin{proof}
Linear functions give $P\ge1$. In the Hilbert space obtained by closing gradients of smooth functions in $L_2(X;V)$, the functional
\[
 \nabla f\longmapsto\E f(X)\ip{v}{X}
\]
is well defined and has norm at most $\sqrt P\,|v|$. Indeed subtract the mean of $f$, then use Cauchy--Schwarz, isotropy and \eqref{eq:poin}. By Riesz representation, choosing representatives on a basis and extending linearly gives a random matrix $A=A(X)$ with
\begin{align*}
 \E\ip{Av}{\nabla f(X)}&=\E f(X)\ip{v}{X},\\
 \E |Av|^2&\le P|v|^2,\qquad \E A=I .
\end{align*}
The last assertion follows by testing linear functions.

There are admissible densities with finite $J(p)$, for example the normalized square of a smooth even bump in a ball inside $K$. For such a density let $Y$ be independent of $X$ with law $p$ and let $S(y)=-\nabla p(y)/p(y)$ on $\{p>0\}$, zero elsewhere. The score $S(Y)$ is centered by integration, with second moment at most $J(p)I$. Define
\[
 b=\frac{1}{2P},\qquad r=(1-3/(4P))^{1/3}.
\]
Then $\E|(I-bA)v|^2\le(1-2b+b^2P)|v|^2=r^3|v|^2$.

The random vector $Z=(1-r)X+rY$ has a smooth centered density supported in $K$ by convolution and convexity. Split $v=bAv+(I-bA)v$ when differentiating a smooth test function at $Z$. Use the gradient identity for the first term with $Y$ fixed and ordinary integration by parts in $Y$ for the second term with $X$ fixed. The result is
\[
 \E\partial_v f(Z)=\E f(Z) W_v,
 \quad
 W_v=\frac{b\ip{v}{X}}{1-r}
       +\frac{\ip{(I-bA)v}{S(Y)}}r .
\]
All random coefficients here are integrable by the displayed second moment bounds. Conditional expectation given $Z$ identifies $\E[W_v\mid Z]$ with the directional score of its density. Indeed integration by parts for that density gives the same equality against every compactly supported smooth test function. Its derivative vanishes at its zeros by nonnegativity.

The two terms of $W_v$ are orthogonal in $L_2$, since the second has conditional mean zero given $X$. By conditional Jensen and the definition of $J$,
\[
 J\le b^2/(1-r)^2+r J(p).
\]
Take the infimum in $p$. Now $1-r\ge(1-r^3)/3=1/(4P)$, so $J\le b^2/(1-r)^3\le16P$.
\end{proof}

\begin{corollary}\label{cor:section}
Under Input~\ref{in:cover}, a covariance-one body with finite Poincar\'e constant $P$ satisfies, simultaneously for all nonzero $E$ and full lattices $N$ in $E$,
\begin{equation}\label{eq:sec}
 E=N+\frac{4\sqrt P}{\tau(N^*)}(K\cap E).
\end{equation}
\end{corollary}
\begin{proof}
Use densities approaching the infimum. For a fixed point of $E$ the lattice points that can occur in coverings at bounded scales lie in a compact set, hence in a finite set. Passing to a subsequence and using closedness of $K$ gives the stated constant.
\end{proof}

The infimum argument needs no regularity of the boundary of $K$. It avoids initializing the calculation with the discontinuous uniform density as a candidate for finite Fisher information. For special $K$ one can also construct an admissible density directly. We do this in Chapter~\ref{ch:examples}.

\chapter{From sections to normed tori}\label{ch:norm}

\section{A transfer theorem}

Fix coordinates in which $B_2^n\subset K\subset R B_2^n$. Consider the following geometric condition with a constant $A>0$.
\begin{equation}\label{eq:condition}
 E=N+\frac{A}{\tau(N^*)}(K\cap E)
\end{equation}
for all nonzero linear subspaces $E$ and lattices $N$ spanning them. The argument also works if \eqref{eq:condition} is known only for the grouped blocks of the particular lattice in question.

\begin{theorem}\label{th:transfer}
Under \eqref{eq:condition} there is a smooth embedding of every $K$-normed torus into $\R^{\lceil C n\log(2n)\rceil}$ with distortion at most $C\max(1,A)R$.
\end{theorem}
\begin{proof}
Take the grouped filtration of \eqref{eq:group}. The spaces and projections will refer to these groups throughout the proof. As before $L_j=P_jT\Lambda$ and $\tau(L_j)\ge1$. Also $\tau(L_j^*)\ge1/2$. Indeed on each block the dual of $N_j/r_j$ has minimum normalized determinant at least $1/2$, and the dual filtration reverses the roles of section and projection. Equivalently one may lift through the blocks, spending $C\sqrt{k_i}$ in Euclidean distance on $N_i/r_i$ by Corollary~\ref{cor:cov}. Either argument gives $\rho(L_j)\le C\sqrt{\dim V_j}$, as needed for Lemma~\ref{lem:samples}.

Use the maps from that lemma in
\[
 \Psi(x)=\bigoplus_j r_j h_j(P_jTx).
\]
For any representative $u$ of $x-y$, write $u_i=P_{E_i}u$. Then
\begin{align*}
 |\Psi(x)-\Psi(y)|^2
 &\le C\sum_j r_j^2 |P_jTu|^2\\
 &=C\sum_i |u_i|^2\sum_{j\le i}(r_j/r_i)^2\\
 &\le (4C/3)|u|^2\le (4C/3)R^2\|u\|_K^2.
\end{align*}
Here grouping is essential to the geometric series. Take the best representative in the norm of $K$.

For the reverse inequality let $z=T(x-y)$, $b_j=\delta_{L_j}(P_jz)$. Choose compatible $v_j$ backwards as in Chapter~\ref{ch:normal} with the following change at indices where $b_j\ge1/4$. Lift $v_{j+1}$ arbitrarily and translate the $E_j$ component modulo $N_j/r_j$ using \eqref{eq:condition}. Since $1/\tau(N_j^*)\le2r_j$, one can achieve
\[
 \|r_jP_{E_j}v_j\|_K\le 2A r_j .
\]
When $b_j<1/4$ keep the shortest representative, which has the prescribed projection by the same uniqueness argument as before.

Let $l$ be the last index where $b_j\ge1/4$, or zero if there is none. The sum of the $K$-lengths for $j\le l$ is at most $4Ar_l$ if $l>0$. Since $b_l\ge1/4$, this is bounded by
\[
 16 A\left(\sum_{j\le l}r_j^2\min(1,b_j^2)\right)^{1/2}.
\]
For the other indices use $B_2^n\subset K$ and orthogonality. Their sum as a vector has $K$-norm at most
\[
 \left(\sum_{j>l} r_j^2 |P_{E_j}v_j|^2\right)^{1/2}
 \le\left(\sum_{j>l} r_j^2 b_j^2\right)^{1/2}.
\]
Together these two vectors form $T^{-1}v_1$, a representative of the original difference. The triangle inequality and \eqref{eq:unit} give
\[
 d_{K,\Lambda}(x,y)\le C\max(1,A)|\Psi(x)-\Psi(y)|.
\]
Finally Lemma~\ref{lem:net} and Proposition~\ref{prop:project} apply with weights $r_j$. Rescaling absorbs the constants of projection.
\end{proof}

\section{Consequences in different positions}

In covariance-one coordinates every unit direction $u$ has $\E\ip{u}{X}^2=1$ for $X$ uniform on $K$. By symmetry the support function $h_K(u)=\max_{x\in K}\ip{u}{x}$ is at least one. Thus $B_2^n\subset K$ by the separating hyperplane theorem. Corollary~\ref{cor:section} and Theorem~\ref{th:transfer} give
\[
 D_2(K)\le C\sqrt{P(K)}\,R(K)
\]
under Input~\ref{in:cover} whenever $P(K)$ is finite. Applying Input~\ref{in:kls} proves the upper estimate of Theorem~\ref{th:overviewnorm}.

Under the same assumptions the upper bound holds for $D_q(K)$ without any extra factor for $1\le q<\infty$. In fact any Euclidean target is linearly isometric to a subspace of a real $L_q$ space. For a standard Gaussian $G$ in the target use
\[
 u\longmapsto \ip{G}{u}/(\E|G_1|^q)^{1/q}.
\]
Rotation invariance proves the isometry. Our dimension bound concerns the Euclidean target before this step. We make no claim here about the least number of atoms in a discrete $L_q$ target.

There is also an unconditional comparison. In any coordinates with $a B_2^n\subset K\subset b B_2^n$ we have
\[
 b^{-1}\delta_\Lambda(x)\le d_{K,\Lambda}(x,0)
                 \le a^{-1}\delta_\Lambda(x).
\]
Theorem~\ref{th:main} therefore gives
\begin{equation}\label{eq:banach}
 D_q(K)\le C\sqrt n\,\inf (b/a),
\end{equation}
where the infimum also ranges over linear changes of coordinates. The infimum is the Banach--Mazur distance to the Euclidean ball. By the symmetric form of John's ellipsoid theorem \cite{John} it is at most $\sqrt n$, hence $D_q(K)\le Cn$ without either input. For the Euclidean ball in covariance-one position $R=\sqrt{n+2}$, so \eqref{eq:banach} already has the correct order.

\section{How symmetry enters}

A linear symmetry of a covariance-one body preserves its uniform measure and covariance and is therefore orthogonal. The symmetry group is closed in the orthogonal group and hence compact. Average $xx^{\mathsf T}$ over the orbit of a farthest point $x$ using normalized Haar measure. The resulting positive operator commutes with the group. If the action is irreducible, its real eigenspaces force the operator to be scalar, and its trace is $R(K)^2$. This verifies the moment hypothesis in Theorem~\ref{th:overviewnorm}. The finite lower bound will only need a measure with that moment, regardless of its origin.

For reducible symmetry groups, different components can have quite different radii. For a Cartesian product of covariance-one bodies the squared radii add. The metric is given by the maximum of the component norms. On a product lattice one can bound distortion using just the individual embeddings and the comparison of the maximum with the square sum. A general lattice can mix the factors. The supremum defining $D_q$ includes such lattices, so it is important that the section argument places no product restriction on the lattice.

\chapter{Vector and matrix balls}\label{ch:examples}

For two important families the upper bounds use only Input~\ref{in:cover} when $p>2$, and neither input when $p\le2$. We give rectangular matrix estimates since the smaller and larger dimensions play different roles.

\begin{theorem}\label{th:examples}
Let $1\le m\le l$, $1\le p\le\infty$ and $1\le q<\infty$. Set
\[
 R_p(n)=\max\{\sqrt n,n^{1/p}\},\qquad
 S_p(m,l)=\sqrt l\,\max\{\sqrt m,m^{1/p}\}.
\]
With the convention $1/\infty=0$,
\begin{align*}
 cR_p(n)/q&\le D_q(B_p^n)\le C R_p(n),\\
 cS_p(m,l)/q&\le D_q(B_{S_p}^{m\times l})
                    \le C S_p(m,l).
\end{align*}
Both lower bounds are unconditional. The upper estimates assume Input~\ref{in:cover} for $p>2$. The Euclidean targets have dimension at most $C d\log(2d)$ for ambient dimension $d$.
\end{theorem}

\section{The vector estimates}

Write $K=n^{1/p} B_p^n$. The cube $[-1,1]^n$ lies in $K$, and the maximum Euclidean length in $K$ is $R_p(n)$ by comparison of power means, with equality on an axis for $p\le2$ and at a cube vertex for $p\ge2$. If $p\le2$, $B_p^n$ itself lies between $n^{1/2-1/p}B_2^n$ and $B_2^n$. Inequality \eqref{eq:banach} gives the upper bound.

For the other range choose a nonzero even smooth bump $g$ supported in $(-1,1)$ and normalized by $\int g^2=1$. Then $p_0(x)=\prod_i g(x_i)^2$ is supported in $K$, centered, and
\[
 \int_{\{p_0>0\}}\frac{|\partial_v p_0|^2}{p_0}
 \le4\int\left|\partial_v\prod_i g(x_i)\right|^2
 =4\|g'\|_2^2 |v|^2.
\]
The mixed terms vanish since $\int gg'=0$. Input~\ref{in:cover} gives \eqref{eq:condition} with a numerical $A$. Apply Theorem~\ref{th:transfer}. This argument handles the endpoints by the same density.

For the lower bound we check the normalization. The volume root $\vol(K)^{1/n}$ is between $2$ and a numerical constant, since $K\subset n B_1^n$ and $\vol(n B_1^n)=2^n n^n/n!$. The covariance of the uniform distribution is scalar by signs and permutations. By \eqref{eq:slice} and its elementary reverse the square root of that scalar is comparable to one. The farthest-point moment condition follows by the same symmetries. The finite lower bound of Theorem~\ref{th:witness} below now applies.

\section{Rectangular matrices}

Put $d=ml$, identify $\R^{m\times l}$ with $\R^d$ by the Frobenius inner product and let
\[
 K=\sqrt l\,m^{1/p} B_{S_p}^{m\times l}.
\]
Comparison of the $m$ singular values shows that $K$ contains $\sqrt l\,B_{S_\infty}$ and has Frobenius outer radius $S_p(m,l)$. Here $\|\cdot\|_{S_\infty}$ is the operator norm, also denoted $\|\cdot\|_{\rm op}$. Equality in the outer radius is realized by rank one or by equal singular values. For $p\le2$ the ratio of outer and inner radii is at most $m^{1/p-1/2}$, so \eqref{eq:banach} gives the required estimate. We give the density for the remaining range.

\begin{lemma}\label{lem:matrixdensity}
There is an even smooth probability density supported in $\sqrt l\,B_{S_\infty}^{m\times l}$ whose directional Fisher information is bounded by $C|v|^2$ in every Frobenius direction $v$, uniformly in $m,l$.
\end{lemma}
\begin{proof}
Let $G$ have independent standard real Gaussian entries. For unit vectors $u,w$, $u^{\mathsf T}Gw$ is standard normal. Take $1/4$-nets on the two unit spheres with sizes at most $9^m$ and $9^l$. For maximizing unit vectors replace them in turn by net points. The loss is at most $\|G\|_{\rm op}/2$, and hence
\[
 \PP\{\|G\|_{\rm op}>2t\}\le 2\cdot9^{m+l}e^{-t^2/2}.
\]
Integration starting at a sufficiently large multiple of $\sqrt l$ gives $\E\|G\|_{\rm op}\le C_0\sqrt l$. This net argument is also discussed in \cite{Vershynin}.

Take $a>2C_0+2$. Form an even cutoff equal to one for operator norm at most $(a+1)\sqrt l$, decreasing linearly to zero at $(a+2)\sqrt l$. It has Lipschitz constant at most $1/\sqrt l$ in Frobenius distance because the operator norm is bounded by the Frobenius norm. Convolve with a nonnegative smooth even probability bump in a Frobenius ball of radius $1/2$. The result $\chi$ has the same Lipschitz bound, equals one for operator norm at most $a\sqrt l$, and vanishes outside $(a+3)\sqrt l\, B_{S_\infty}$.

Write $\phi$ for the standard Gaussian density and $Z=\int\chi^2\phi$. We have $1/2\le Z\le1$ by Markov's inequality. For $p_0=\chi^2\phi/Z$ and a unit vector $v$,
\begin{align*}
 \int_{\{p_0>0\}}\frac{|\partial_v p_0|^2}{p_0}
 &\le\frac4Z\int\left|\partial_v\chi
                   -\tfrac12\chi\ip{x}{v}\right|^2\phi(x)\dd x\\
 &\le\frac8Z\left(1/l+1/4\right).
\end{align*}
Scale the random matrix by $1/(a+3)$, which multiplies the Fisher bound by $(a+3)^2$. Evenness gives centering, and the support is now as asserted.
\end{proof}

Thus Input~\ref{in:cover} and Theorem~\ref{th:transfer} give the remaining upper estimate. The use of a Frobenius Lipschitz cutoff avoids differentiating a choice of singular vectors at multiplicities.

\section{Volume and the farthest orbit}

We show $\vol_d(K)^{1/d}\asymp1$ with constants independent of $p$. First $\|G\|_{S_p}\le m^{1/p}\|G\|_{\rm op}$, so a fixed dilation of $K$ captures at least half of standard Gaussian mass by the preceding calculation. The Gaussian density is at most $(2\pi)^{-d/2}$, proving the lower estimate.

For the upper bound let $h_K$ be the support function. Singular value decomposition gives
\[
 \ip{G}{X}\le \|G\|_{\rm op}\|X\|_{S_1}
 \le\|G\|_{\rm op}\,m^{1-1/p}\|X\|_{S_p}.
\]
Consequently $\E h_K(G)\le C ml=Cd$. Since $G/|G|$ is uniform on the sphere independently of $|G|$ and $\E|G|\asymp\sqrt d$, the mean support on the sphere is at most $C\sqrt d$. For the latter expectation bound one may use $\E|G|^2=d$, $\E|G|^4=d(d+2)$ and Cauchy--Schwarz on the event $|G|^2\ge d/2$.

By the Brunn--Minkowski inequality \cite{Schneider}, a finite Minkowski average of rotations of $K$ has volume at least that of $K$. Approximate Haar measure on the orthogonal group by finite probability measures. The corresponding averages of support functions converge uniformly on the sphere by compactness and uniform continuity. The limiting body is the Euclidean ball of radius equal to the mean support. Containment in slightly larger balls gives
\[
 \vol_d(K)^{1/d}\le C\sqrt d\,\vol_d(B_2^d)^{1/d}\le C'.
\]
This argument needs no asymptotic formula for matrix ball volumes.

Independent changes of row and column signs annihilate every off-diagonal covariance entry, since any two distinct positions differ in a row or column. Row and column permutations make the diagonal entries equal. This applies to the uniform law on $K$ and to the orbit of any farthest matrix. By \eqref{eq:slice} and the volume estimates, the uniform standard deviation in any unit direction is comparable to one. Therefore the isotropic radius is comparable to $S_p(m,l)$ and the normalized farthest orbit has the required moment. Theorem~\ref{th:witness} gives the lower estimate, proving Theorem~\ref{th:examples} and in particular \eqref{eq:vecmain} and \eqref{eq:matmain} with the stated qualifications.

At $m=l$ the trace norm gives order $m^{3/2}$ and the operator norm gives order $m$ under Input~\ref{in:cover}.

\chapter{Finite witnesses from sections}\label{ch:finite}

\section{An affine quantity}

The spectral test at the end of Chapter~\ref{ch:core} uses a continuum of translations and the Hilbert norm. We now replace it by a finite set of steps and a counting estimate. This will give a lower bound for every finite target exponent, simultaneously on a single finite space. A useful way to choose the steps is to optimize a volume ratio over all dimensions.

For independent columns $b_1,\ldots,b_k\in K$, let $B:\R^k\to V$ send the standard basis to those columns. Put
\[
 K_B=\{z:Bz\in K\},\qquad J_B=\sqrt{\det(B^{\mathsf T}B)}.
\]
Define
\begin{equation}\label{eq:delta}
 \Delta(K)=\sup_{1\le k\le n,\ B}
 \vol_k(K_B)^{-1/k}
 =\sup_{k,B}\left(\frac{J_B}{\vol_k(K\cap\spn B)}\right)^{1/k},
\end{equation}
where $\spn B$ denotes the column space. The first expression makes invariance under invertible linear maps immediate. Since $B_1^k\subset K_B$, each candidate is at most $(k!/2^k)^{1/k}\le k/2$. In dimension one a boundary point gives $1/2$.

\begin{theorem}[Finite witnesses]\label{th:witness}
For every symmetric convex body $K$ in dimension $n$ there are a full lattice $\Lambda$ and an elementary Abelian subgroup $H$ of its torus, with $|H|=2^n$, for which
\[
 c_q(H)\ge c\Delta(K)/q\qquad(1\le q<\infty).
\]
Here and below the metric on a subgroup is the restriction of $d_{K,\Lambda}$. One can instead take a cyclic subgroup of a possibly different torus of order at most $64^n$. Moreover
\[
 \Delta(K)\ge c\sqrt n,
 \qquad
 \Delta(K)\ge cR(K)
\]
where the second inequality assumes the farthest-point moment hypothesis of Theorem~\ref{th:overviewnorm}.
\end{theorem}

We prove the elementary Abelian statement in this chapter and the cyclic statement in Chapter~\ref{ch:cyclic}. The passage from a small subgroup killed by two to the full two-torsion is harmless because enlarging the domain can only increase its least distortion.

\begin{lemma}\label{lem:det}
Suppose $K$ supports a probability measure of second moment $\sigma^2 I$. Then
\[
 \Delta(K)\ge (n!)^{1/(2n)}\sigma/\vol_n(K)^{1/n}.
\]
\end{lemma}
\begin{proof}
Sample $n$ columns independently from the measure. Expand the squared determinant as a double sum over permutations. By independence of columns, each factor in its expectation is an entry of the second moment matrix. The contribution vanishes unless the permutations agree. The expectation is $n!\sigma^{2n}$, so some columns attain at least this squared volume. The assertion follows using $k=n$ in \eqref{eq:delta}.
\end{proof}

For uniform covariance one, $\vol_n(K)^{1/n}\le C$ by the elementary side of \eqref{eq:slice}. Use $\sigma=1$ and then $\sigma=R(K)/\sqrt n$ when available. The estimate $n!\ge(n/e)^n$ gives both bounds claimed in the theorem.

\section{All coordinate projections at once}

For fixed $k$ the supremum in \eqref{eq:delta} is attained. Indeed, choose a convergent subsequence of columns in the compact body. Degeneracy forces $J_B$ to vanish in the limit while every $k$-section has volume bounded below by that of a fixed inscribed $k$-ball. For an injective limit the norms $z\mapsto\|Bz\|_K$ converge uniformly on the sphere and stay bounded away from zero. Inclusions by factors tending to one give volume convergence. Thus we can take a maximizing pair $k,B$ over the finite list of dimensions. Write $D=\Delta(K)$ and $A=K_B$. We then have $\vol_k A=D^{-k}$.

\begin{lemma}[Projection control]\label{lem:projection}
For a subset $I$ of $d$ coordinates in $\R^k$ with coordinate projection $P_I$,
\[
 \vol_d(P_I A)\le\binom kd D^{-d}.
\]
\end{lemma}
\begin{proof}
For $0<d<k$ the complementary section $A\cap\R^{I^c}$ is the body in coordinates given by the remaining $k-d$ columns. By maximality across dimensions,
\[
 \vol_{k-d}(A\cap\R^{I^c})\ge D^{-(k-d)}.
\]
Use the section-projection inequality of Rogers and Shephard \cite{RogersShephard}. We recall its short proof here. For $y\in P_I A$ let $s$ be its gauge in $P_I A$. For $s>0$ choose a point of $A$ above $y/s$. Convexity places a translate of $(1-s)(A\cap\R^{I^c})$ in the fibre above $y$. At $s=0$ use the section itself. The average of $(1-s)^{k-d}$ on the projection is
\[
 d\int_0^1 s^{d-1}(1-s)^{k-d}\dd s=\binom kd^{-1},
\]
since the sublevel sets of the gauge are dilates. Integration gives the product of the section and projection volumes bounded by $\binom kd\vol_k A$. Substitute the two volume bounds. At $d=0,k$ the statement is equality, with zero-dimensional volume one.
\end{proof}

The gain from taking a maximum across dimensions is that the preceding proof uses the very same $D$ for every complementary section. A determinant estimate for $n$ columns alone would give no such control over nearly dependent subsets.

\begin{proposition}[Integer count]\label{prop:integer}
With $B,k,D$ as above and every $t\ge0$,
\[
 \#\{z\in\Z^k:\|Bz\|_K\le tD\}
 \le\sum_{d=0}^k\binom kd^2 t^d
 \le(1+\sqrt t)^{2k}.
\]
\end{proposition}
\begin{proof}
Surround each counted lattice point by a unit cube. Up to null boundaries the cubes are disjoint and their union lies inside $tD A+[-1/2,1/2]^k$. The volume of this Minkowski sum equals
\[
 \sum_{I\subseteq[k]}\vol_{|I|}(P_I(tD A)).
\]
To see the identity, adding a segment of length one in a coordinate direction increases the volume by the volume of the orthogonal projection. This follows by integrating the lengths of interval fibres, which increase by one over the projection. Repeat in the other coordinates, noting that their segments commute with the earlier projections. The formula also holds at $t=0$ directly. Apply Lemma~\ref{lem:projection} and group contributions by $d$. The final inequality bounds a sum of squares by the square of the sum of the nonnegative terms $\binom kd t^{d/2}$.
\end{proof}

\section{A finite quotient inside the torus}

Let $\pi:\Z^k\to G$ be a surjection onto a finite group written additively, and set $E=\spn B$. In $E$ take $\Lambda_E=B\ker\pi$, a full lattice since the kernel has finite index. Put $R_0=\max_{x\in K}|x|$ in the current coordinates. Adjoin in $E^\perp$ the cubic lattice of spacing $M>R_0 tD$ in any orthonormal basis, with no addition if $E=V$. Call the resulting direct sum $\Lambda$. Then
\[
 \pi(z)\longmapsto [Bz]\in V/\Lambda
\]
is a well-defined injective homomorphism. Its generator steps $\pi(e_i)$ have length at most one. Any representative involving a nonzero complementary lattice component has Euclidean length at least $M$, hence $K$-norm greater than $tD$. Thus Proposition~\ref{prop:integer} gives
\begin{equation}\label{eq:smallball}
 \#\{x\in G:d_{K,\Lambda}(x,0)\le tD\}
                 \le(1+\sqrt t)^{2k}.
\end{equation}
The distance in this display permits arbitrary integer coefficients in the generators. Counting only words of small Hamming weight would leave open the possibility of shorter representatives with large signed coefficients.

\section{A walk inequality for all target exponents}

On a finite Abelian group let $x,y$ be independent uniform points and $W$ an independent symmetric step. Use the top spectral gap
\[
 \gamma=1-\max_{\chi\ne1}\E\chi(W)
\]
over complex characters. Symmetry makes these expectations real. For Hilbert-valued $f$, Parseval gives
\begin{equation}\label{eq:walk}
 \E\|f(x+W)-f(x)\|^2
 \ge\gamma\,\E\|f(x)-f(y)\|^2 ,
\end{equation}
since the multiplier on the left is $2(1-\E\chi(W))$ and on the right before $\gamma$ it is two on the nonconstant modes. Negative eigenvalues cause no difficulty. We also need the following variant of the usual expander argument \cite{Matousek}.

\begin{lemma}\label{lem:qwalk}
For $\gamma>0$, $1\le q<\infty$ and $L_q$-valued $f$,
\[
 (\E\|f(x)-f(y)\|_q^q)^{1/q}
 \le\frac{Cq}{\gamma}
      (\E\|f(x+W)-f(x)\|_q^q)^{1/q}.
\]
For $q\ge2$ the denominator $\gamma$ can be replaced by $\sqrt\gamma$ with an adjusted constant.
\end{lemma}
\begin{proof}
First take a scalar $g$ with median $a$ and put $h=(g-a)_+$. For any set $S$ of mass $\beta\le1/2$ apply \eqref{eq:walk} to its indicator. The absolute difference equals its square, so its mean over a step is at least $2\gamma\beta(1-\beta)\ge\gamma\beta$. Integrate over positive superlevel sets of $h^q$ to get
\[
 \gamma\,\E h^q\le\E|h(x+W)^q-h(x)^q|.
\]
For $q>1$, the right side is at most
\[
 2q(\E h^q)^{1-1/q}
         (\E|g(x+W)-g(x)|^q)^{1/q}
\]
by the mean value theorem, stationarity, the Lipschitz property of positive part and H\"older. At $q=1$ the Lipschitz property alone suffices. Divide when the moment is positive. Treat $(a-g)_+$ in the same way and apply the triangle inequality through $a$.

For the stronger bound apply \eqref{eq:walk} to $h^{q/2}$. Its variance is at least $\E h^q/2$ by Cauchy--Schwarz since $h$ is positive on a set of mass at most half. Bound the squared increment by the mean value theorem and H\"older to get
\[
 \gamma\,\E h^q\le
 Cq^2(\E h^q)^{1-2/q}
          (\E|g(x+W)-g(x)|^q)^{2/q}.
\]
For $q=2$ use the Lipschitz estimate directly. The negative part and triangle inequality give the scalar result. Raise the scalar inequalities to the $q$-th power and integrate in the target variable. All sums on the domain are finite, so representatives may be fixed simultaneously.
\end{proof}

\section{The binary construction}

Suppose first $k$ is sufficiently large. Choose $C_0\subset\F_2^k$ of dimension $\lfloor k/2\rfloor$ with every nonzero dual word of weight at least $\alpha k$ for a numerical $\alpha>0$. Indeed for a uniform subspace of that dimension each nonzero word belongs to its dual with probability at most $2^{-\lfloor k/2\rfloor}$. The number of words of weight at most $\alpha k$ is at most $2^{k H_2(\alpha)}$ for $0<\alpha<1/2$, where
\[
 H_2(s)=-s\log_2 s-(1-s)\log_2(1-s).
\]
This follows by summing the binomial probabilities with parameter $\alpha$ and bounding the weight per word below on this range. Choose $H_2(\alpha)<1/4$ and apply the union bound. This is the usual random linear code argument, see \cite{MS}.

Use $\pi$ given by reduction modulo two followed by the quotient $G=\F_2^k/C_0$. The uniform coordinate step has character eigenvalues $1-2\wt(v)/k$ for $v\in C_0^\perp$, so $\gamma\ge2\alpha$. Choose a numerical $t>0$ with $(1+\sqrt t)^2\le2^{1/8}$. By \eqref{eq:smallball}, since $|G|\ge2^{k/2}$, at least half the elements have distance at least $tD$. The same is true for differences of independent uniform elements.

Any noncontracting map into $L_q$ with Lipschitz constant $L$ therefore has pairwise $q$-moment norm at least $tD/2$ and step $q$-moment norm at most $L$. Lemma~\ref{lem:qwalk} gives $L\ge cD/q$. No choice in this construction depends on $q$. The subgroup lies in $(\tfrac12\Lambda)/\Lambda$, which has order $2^n$, proving the elementary Abelian assertion by restriction. When $k$ stays below the required numerical threshold, $D\le k/2$ is bounded and the trivial lower bound one on the full two-torsion suffices. This proves the lower part of Theorem~\ref{th:overviewnorm} and hence completes its proof.

\chapter{Character orders and cyclic witnesses}\label{ch:cyclic}

\section{An estimate for random generators}

Let $G$ be a finite Abelian group of order $N\ge2$ and rank $r$, by which we mean the least size of a generating set. For a positive integer $d$ write $Q=N^{1/d}$. Take $d$ independent uniform samples $g_i$ in $G$, with repetitions permitted. Write $\chi(g_i)=e^{2\pi i x_i(\chi)}$ with $-1/2\le x_i(\chi)<1/2$. We give an estimate that applies even when $Q$ grows without bound. It complements the logarithmic-generator regime in the random Cayley graph theorem of Alon and Roichman \cite{AR}. For sharper probability laws and asymptotics in related models see Hermon and Olesker-Taylor \cite{HOT}.

\begin{lemma}\label{lem:orders}
Suppose $d\ge\max(4,2r)$. With probability at least $1-Ce^{-cd}$, simultaneously for all nontrivial characters,
\begin{equation}\label{eq:chars}
 \sum_{i=1}^d x_i(\chi)^2\ge b^2 d/Q^2,
 \qquad b=10^{-4}.
\end{equation}
On this event the samples generate $G$ and the walk taking a uniformly chosen sample with an independent uniform sign has gap at least $8b^2/Q^2$.
\end{lemma}
\begin{proof}
For a character of order $k$ the phases are independent uniform representatives of multiples of $1/k$ modulo one. If $k>100Q$, place disjoint cubes of side $1/k$ about all offending grid points in the half-open unit cube. Their union, with cubes allowed to extend beyond that unit cube, is contained in the Euclidean ball of radius $\sqrt d(b/Q+1/(2k))$. The volume of the union is the probability of a violation for this character. As $\vol(\sqrt d\,B_2^d)\le5^d$, the probability is bounded by
\[
 [5(b/Q+1/(2k))]^d\le(1/(10Q))^d.
\]
There are $N=Q^d$ characters in total.

For $2\le k\le100Q$ a violation requires at least $0.99d$ phases of absolute value at most $10b/Q$. The probability for one phase is at most
\[
 1/k+20b/Q\le1.2/k.
\]
The number of choices of exceptional coordinates is at most $2^{H_2(0.01)d}$. At most $k^r$ characters have order $k$, since their values on a generating tuple of size $r$ determine them and must be $k$-th roots of unity. Thus the probability for these orders is bounded by
\begin{align*}
 &2^{H_2(0.01)d}\sum_{k\ge2}k^{d/2}(1.2/k)^{0.99d}\\
 &\qquad=\big[2^{H_2(0.01)}\sqrt2\,(0.6)^{0.99}\big]^d
              \sum_{k\ge2}(2/k)^{0.49d}.
\end{align*}
The bracket is less than $0.91$, and the final sum is bounded by the convergent sum at $d=4$. Together these bounds give the stated probability.

For the walk, $1-\cos(2\pi x)\ge8x^2$ on $[-1/2,1/2]$, so its nontrivial multipliers are at most $1-8b^2/Q^2$. A proper subgroup generated by the samples would admit a nontrivial character of $G$ trivial there, obtained from the quotient. This contradicts \eqref{eq:chars}.
\end{proof}

The order split is useful even when the ambient group is cyclic. For a character of order two, many of the phases can be exactly zero. Replacing the grid by a continuous uniform law would give a bound that is too small when $Q$ is large.

\section{A cyclic alternative to the binary quotient}

\begin{proof}[Cyclic part of Theorem~\ref{th:witness}]
Choose a maximizing dimension $k$ and column matrix $B$ as in Chapter~\ref{ch:finite}. For sufficiently large $k$ use Lemma~\ref{lem:orders} with $d=k$ and $G=\Z/64^k\Z$. Since $Q=64$, there exists a surjective homomorphism $\pi:\Z^k\to G$ such that the signed generator walk has an absolute positive spectral gap. Use exactly the lattice construction of \eqref{eq:smallball}, taking $t=1$. At most $4^k$ elements are within distance $\Delta(K)$ of the identity. As $4^k\le64^k/2$, the pairwise $q$-moment norm is at least $\Delta(K)/2$ for any noncontracting embedding. The signed steps have norm at most one. Apply Lemma~\ref{lem:qwalk} as before. If $k$ is bounded use $\Delta(K)\le k/2$ and any subgroup of order two.
\end{proof}

There is a more flexible statement if the order is prescribed above this threshold. We include it because it illustrates the different uses of the gap in the two ranges of exponents.

\begin{proposition}\label{prop:flexible}
Let $k$ be a maximizing dimension in \eqref{eq:delta}. For every integer $N\ge64^k$ some $K$-normed torus contains a cyclic subgroup $G$ of order $N$ with
\[
 c_q(G)\ge c\Delta(K)/q\quad(2\le q<\infty).
\]
The same holds for any specified Abelian group of order $N$ and rank at most $k/2$.
\end{proposition}
\begin{proof}
For large $k$ use Lemma~\ref{lem:orders}, with $Q=N^{1/k}$. Use \eqref{eq:smallball} with $t=Q/16$, choosing the complementary spacing accordingly. The proportion of short points is at most
\[
 (Q^{-1/2}+1/4)^{2k}\le(3/8)^{2k}.
\]
The $q$-moment norm of pairwise distances is thus at least $cQ\Delta(K)$. The square root of the spectral gap is at least $c/Q$. The strengthened part of Lemma~\ref{lem:qwalk} cancels $Q$. For bounded $k$, any group with at most $n$ generators embeds as a subgroup of the standard torus by the decomposition into cyclic factors. Use $c_q\ge1$.
\end{proof}

The selected spacing matters only to exclude short combinations involving directions perpendicular to the generating section. The complement plays no role in the spectrum. In particular these constructions do not require that the ambient lattice come from a code defined in all $n$ coordinates.

\chapter{A volume test for every norm}\label{ch:volume}

\section{Replacing the outer radius}

The bound by $R(K)$ is sharp in the presence of an appropriate set of farthest points. A body with few long directions suggests a different question. Can the finite lower bound in terms of $\Delta(K)$ be compared to the full distortion without any symmetry hypothesis beyond central symmetry? We give a comparison up to a power of a logarithm. It uses Input~\ref{in:cover} alone.

For linear surjections $T:\R^n\to\R^d$ define
\[
 V(K)=\sup_{d,T,\,y_i\in TK}
      \left(\frac{|\det[y_1,\ldots,y_d]|}{\vol_d(TK)}\right)^{1/d},
 \qquad 1\le d\le n .
\]
The difference from \eqref{eq:delta} is that this definition uses quotient balls. Both expressions are invariant under invertible changes of the original coordinates. Moreover
\begin{equation}\label{eq:vdelta}
 V(K)\le\Delta(K).
\end{equation}
Indeed it suffices to consider an invertible column matrix $Y=[y_i]$. Lift its columns to columns of $B$ in $K$ with $TB=Y$. These columns are independent. If $Bz\in K$ then $Yz\in TK$. Thus $K_B\subset Y^{-1}(TK)$ and taking inverse volume roots gives \eqref{eq:vdelta}. Taking $d=n$ and using Lemma~\ref{lem:det} in covariance-one coordinates also gives $V(K)\ge c\sqrt n$.

\begin{theorem}\label{th:volume}
For every symmetric convex body under Input~\ref{in:cover},
\[
 \frac{c}{q}\Delta(K)\le D_q(K)
 \le C\log^{5/2}(2n)\,V(K)
 \quad (1\le q<\infty).
\]
The lower bound and \eqref{eq:vdelta} hold without the input. The lower bound is realized up to the indicated constant on either type of subgroup from Theorem~\ref{th:witness}. The upper bound has a Euclidean target of dimension $O(n\log(2n))$ before the Gaussian isometry.
\end{theorem}

\section{Gaussian means and supported densities}

Use coordinates with $K\subset B_2^n$ and write
\[
 w=w(K)=\E\|G\|_K
\]
for a standard Gaussian $G$. The polar body $K^\circ$ consists of $y$ with $h_K(y)\le1$. By symmetry, $\|x\|_K\ge|\ip{x}{y}|$ for every $y\in K^\circ$. Taking Gaussian expectations and then the supremum gives
\begin{equation}\label{eq:polar}
 L:=\max_{y\in K^\circ}|y|\le\sqrt{\pi/2}\,w,
 \qquad \|x\|_K\le L|x|.
\end{equation}
The second inequality is polar duality. We claim
\begin{equation}\label{eq:gw}
 D_q(K)\le Cw
\end{equation}
under Input~\ref{in:cover}. This step is an ambient density construction, so it does not require passing to conditional Gaussian laws on each section.

Indeed put $A=wK$. The gauge of $A$ is Lipschitz with constant at most $\sqrt{\pi/2}$ and has Gaussian expectation one. Use a cutoff that is one on $3A$, decreases linearly in the gauge to zero at $4A$ and vanishes outside. Smooth by convolution with an even probability bump of sufficiently small Euclidean radius, say $1/4$. The result is even, equals one on $2A$, vanishes outside $5A$ and has Lipschitz constant at most $\sqrt{\pi/2}$. Since $\PP\{G\in2A\}\ge1/2$, the squared cutoff times the Gaussian density normalizes with factor at most two. The proof of Lemma~\ref{lem:matrixdensity} now gives a smooth centered density of bounded directional Fisher information supported in $5A$. The body $5A$ contains the Euclidean unit ball by \eqref{eq:polar} and lies in $5w B_2^n$. Input~\ref{in:cover} gives \eqref{eq:condition} for $5A$ with a numerical constant. Theorem~\ref{th:transfer} and invariance of distortion under rescaling prove \eqref{eq:gw}.

\section{A minimizing position}

Minimize $w$ over linear images of $K$ in $B_2^n$. The allowed matrices are bounded because $K$ contains a ball. As such matrices approach a singular matrix, the inradius of the images tends to zero, as is seen by testing a direction in the kernel of the limiting transpose. Then $L$ tends to infinity and \eqref{eq:polar} forces $w$ to diverge. Continuity on invertible matrices follows by dominated convergence locally. Thus a minimum is attained. The symmetric ellipsoid theorem \cite{John} supplies a position between $n^{-1/2}B_2^n$ and $B_2^n$, hence the minimum is at most $n$.

Use a minimizing position for the rest of the proof. Write $u(g)=\nabla\|g\|_K$ at differentiability points and zero elsewhere. By Lipschitz continuity the gradient exists almost everywhere by Rademacher's theorem. Supporting hyperplanes and homogeneity give $u(g)\in K^\circ$ and $\ip{u(g)}{g}=\|g\|_K$ almost everywhere. In particular $|u|\le C n$.

\begin{lemma}\label{lem:contact}
There is a probability law of $X$ on $K\cap S^{n-1}$ with
\[
 \E[u(G)G^{\mathsf T}]=wQ,\qquad Q=\E XX^{\mathsf T}.
\]
\end{lemma}
\begin{proof}
The contact set is nonempty, since a strict inclusion in a smaller ball permits dilation. Write $M=\E[u(G)G^{\mathsf T}]$. The derivative of $w((I+tB)K)$ at zero is $-\Tr(B^{\mathsf T}M)$. Indeed the gauge at $G$ is the original gauge at $(I+tB)^{-1}G$, and the difference quotients are dominated locally by $C_B L|G|$. Testing instead the path $\exp(tB)$ for skew-symmetric $B$ gives zero by rotation invariance, so $M$ is symmetric. Homogeneity gives $\Tr M=w$.

If $M/w$ is outside the compact convex hull of $xx^{\mathsf T}$ for contact points $x$, strict separation by a symmetric matrix, shifted by a scalar identity since all traces are one, gives $B$ with
\[
 \Tr(BM)>0,\qquad x^{\mathsf T}Bx<0
                    \quad(x\in K\cap S^{n-1}).
\]
For small positive $t$ the map $I+tB$ still sends $K$ into the unit ball. Indeed the linear term in $|(I+tB)x|^2$ is uniformly negative near the compact contact set. Outside that neighborhood there is a uniform gap from one. The variation would decrease $w$, a contradiction. Express $M/w$ as a convex combination in the hull.
\end{proof}

\section{A logarithmic estimate for the linear Gaussian part}

We need
\begin{equation}\label{eq:pisier}
 w\,\E h_K(QG)\le C\log(2n).
\end{equation}
This is a finite-dimensional Gaussian projection estimate in the spirit of Pisier's work \cite{Pisier}. We give the proof, since the logarithmic dependence affects the final exponent.

Choose $v(g)$ in a finite subset of $K$ to maximize $\ip{v(g)}{Qg}$, breaking ties by index. For correlated standard Gaussians $G,G_\rho$ with cross-covariance $\rho I$, put
\[
 F(\rho)=\E\ip{u(G)}{v(G_\rho)},\qquad -1<\rho<1.
\]
By polarity $|F|\le1$. Expand both functions in orthonormal multivariate Hermite polynomials for standard Gaussian measure \cite{Janson}. Terms with different multi-indices pair to zero, and equal indices $\alpha$ give a factor $\rho^{|\alpha|}$. This follows by taking expectations of the product of the generating functions
\[
 e^{\ip{s}{G}-|s|^2/2},\qquad
 e^{\ip{t}{G_\rho}-|t|^2/2}
\]
and comparing coefficients with $e^{\rho\ip{s}{t}}$. Passing from polynomials by $L_2$ approximation is valid by Cauchy--Schwarz. Thus $F(\rho)=\sum_{j\ge0} a_j\rho^j$ with
\[
 \sum_j |a_j|\le(\E|u(G)|^2\,\E|v(G)|^2)^{1/2}\le C n.
\]
Since the linear basis elements are the coordinate functions, Lemma~\ref{lem:contact} gives
\[
 a_1=\E\ip{wQG}{v(G)}.
\]
Keeping the terms of degree at most $m=\lceil C'\log(2n)\rceil$ gives a polynomial bounded by two on $[-1/2,1/2]$, since the tail there is at most $Cn2^{-m}$. Bernstein's polynomial inequality at the midpoint gives $|a_1|\le4m$, by rescaling that interval to $[-1,1]$ \cite{BE}. Take increasing finite subsets with dense union in $K$. The maxima converge to $h_K(QG)$ and are bounded in absolute value by $|QG|$. Dominated convergence proves \eqref{eq:pisier}.

\section{Finding a quotient of sufficient volume}

Let $\lambda_1\ge\cdots\ge\lambda_n\ge0$ be the eigenvalues of $Q$, with sum one. Since $\sum_{i\le n}1/i\le1+\log n$, some $d$ has $d\lambda_d\ge1/(1+\log n)$. Let $P$ project to the first $d$ eigenvector coordinates. With independent copies $X_i$ of the contact vector, the determinant expansion as in Lemma~\ref{lem:det} gives
\[
 \E\det[PX_1,\ldots,PX_d]^2
 =d!\prod_{i=1}^d\lambda_i\ge d!\lambda_d^d.
\]
By the definition of $V(K)$ this implies
\[
 \vol_d(PK)^{1/d}\ge c\sqrt{d\lambda_d}/V(K).
\]

Since $Q^2\succeq\lambda_d^2 P^{\mathsf T}P$, the Gaussian $QG$ has the law of $\lambda_d P^{\mathsf T}G_d$ plus independent centered Gaussian noise. By Jensen's inequality and the rotation average argument of Chapter~\ref{ch:examples},
\begin{align*}
 \E h_K(QG)&\ge\lambda_d \E h_{PK}(G_d)\\
 &\ge c\lambda_d d\,\vol_d(PK)^{1/d}\\
 &\ge c'(d\lambda_d)^{3/2}/V(K).
\end{align*}
For the middle inequality the spherical mean support is at least the volume radius, and $\E|G_d|\asymp\sqrt d$. Combining with \eqref{eq:pisier} yields $w\le C\log^{5/2}(2n)V(K)$. This proves Theorem~\ref{th:volume} by \eqref{eq:gw} and Theorem~\ref{th:witness}.

In particular, conditional on the fibre covering estimate, $V(K)$ and $\Delta(K)$ differ by at most a factor $C\log^{5/2}(2n)$ by taking $q=2$. Their unconditional comparison in the other direction was the direct lifting argument \eqref{eq:vdelta}. The two sources of the upper logarithms are visible separately in the Gaussian linear estimate and in the choice of the eigenvalue threshold.

\chapter{A transition for random cyclic metrics}\label{ch:random}

\section{The statement and the scales}

We now prescribe the order of a cyclic quotient and choose its generators at random. Take $N\ge64^n$, $Q=N^{1/n}$ and independent uniform elements $g_1,\ldots,g_n$ in $\Z/N\Z$. Write $\pi(z)=\sum_i z_i g_i$ for $z\in\Z^n$ and $L=\ker\pi$. On generation define
\[
 d_p(x,y)=\min_{\pi(z)=x-y}\|z\|_p,\qquad 1\le p\le\infty .
\]
The minimum exists by discreteness, and addition of representatives proves the triangle inequality. For $p=1$ one counts individual signed steps. For $p=\infty$ one counts rounds in which each listed generator can be used at most once with either sign. Set
\[
 A_p=n^{1/p}\min\{\sqrt n,Q\}^{(1-2/p)_+}.
\]

\begin{theorem}\label{th:random}
Except on an event of probability at most $Ce^{-cn}$, $\pi$ is onto and simultaneously for $1\le p\le\infty$ and $2\le q<\infty$,
\[
 c A_p/q\le c_q(\Z/N\Z,d_p)\le C A_p .
\]
A single map into $\R^{\lceil C n\log(2n)\rceil}$ gives the upper distortion bounds for all $p$, with the normalization of lengths allowed to depend on $p$. The upper bounds hold also for $1\le q<2$.
\end{theorem}

For $q=2$ this is \eqref{eq:cyclicintro}. At $p=\infty$ the expression increases with $Q$ until $Q=\sqrt n$. At $p=2$ the result is independent of $Q$. There are two reasons for this change of behavior. Truncation of Euclidean distances is possible at a scale comparable to $Q$, and short integer representatives obey a stronger power comparison than arbitrary real vectors. The other side of the estimate comes from a walk using about $\min(n,Q^2)$ coordinates at once.

\section{The kernel and a box of representatives}

We prove two events in addition to \eqref{eq:chars}. All failure bounds are uniform in $N$. It suffices to prove them for $n\ge4$, since increasing $C$ makes the probability assertion vacuous in the other dimensions.

\begin{lemma}\label{lem:kernel}
Except with probability $Ce^{-cn}$, every nonzero vector in $L$ has Euclidean length at least $b\sqrt n Q$, with $b=10^{-4}$.
\end{lemma}
\begin{proof}
For fixed nonzero $z$ put $d=\gcd(z_1,\ldots,z_n,N)$. The homomorphism on the tuple of generators given by the linear combination $z$ has image the subgroup of multiples of $d$. This follows from B\'ezout's identity. Thus $\PP\{z\in L\}=d/N$. A vector of prohibited length has $d\le b\sqrt n Q$. For a fixed $d$, divide all its coordinates by $d$, surround the resulting integer points by disjoint unit cubes and bound the volume of their union by the ball estimate. This counts at most
\[
 [5(bQ/d+1/2)]^n
\]
candidates. For $d\le Q/16$ this is at most $(Q/(5d))^n$ because $5(b+1/32)<1/5$. For larger $d$ it is at most $3^n$. A union bound therefore gives failure at most
\[
 5^{-n}\sum_{d\ge1}d^{1-n}
   + C n Q^2(3/Q)^n .
\]
To see the second bound, sum the integer weights $d$ up to $b\sqrt n Q$, with an empty sum when that endpoint is below one. The expression decays exponentially since $Q\ge64$ and $n\ge4$.
\end{proof}

\begin{lemma}\label{lem:box}
Except with probability $Ce^{-cn}$ every element has a representative in $\Z^n$ with all coordinates between $0$ and $8Q$.
\end{lemma}
\begin{proof}
Given the generators let $\nu$ be the law of $\sum_i Z_i g_i$ for independent uniforms $Z_i$ on $\{0,\ldots,M-1\}$, $M=\lceil4Q\rceil$. For a character $\chi$ let $\widehat\nu(\chi)=\E_\nu\overline{\chi}$. If $\chi$ has order $k$, independence of the generators and orthogonality on the $k$-point grid give
\[
 \E_g|\widehat\nu(\chi)|^2
 =\PP\{Z_1\equiv Z'_1\bmod k\}^{\,n},
\]
where $Z'_1$ is independent with the same law. Indeed expanding a squared absolute value introduces the difference of two copies, and averaging the character over one uniform generator detects divisibility of that difference by $k$.

For $k\ge M$ the collision probability is $1/M$. For $k<M$ write $M=ak+r$ with $0\le r<k$. There are $r$ residue classes of size $a+1$ and $k-r$ of size $a$. The collision probability is
\[
 \frac1k+\frac{r(k-r)}{k M^2}
 \le\frac1k+\frac{k}{4M^2}\le\frac5{4k}.
\]
At most $k$ characters of a cyclic group have order $k$. It follows that
\[
 \E_g\sum_{\chi\ne1}|\widehat\nu(\chi)|^2
 \le N M^{-n}+\sum_{k\ge2}k(5/(4k))^n
 \le Ce^{-cn}.
\]
The first term is bounded by $4^{-n}$ and the tail is controlled by comparison with $n=4$. Except with the stated probability the sum is less than one. Fourier inversion then gives
\[
 N(\nu*\nu)(x)
 =1+\sum_{\chi\ne1}\widehat\nu(\chi)^2\chi(x)>0
\]
at every $x$, since the absolute value of the sum is less than one. Every such point is a sum of two representatives with coordinates at most $M-1$, and $2(M-1)\le8Q$.
\end{proof}

Henceforth fix a tuple satisfying both lemmas and Lemma~\ref{lem:orders}. No additional event will depend on either exponent.

\section{One embedding for all source exponents}

The shortest vector bound forces $\tau(L)\ge bQ$. Indeed for a rank-$k$ sublattice in its span an open ball of radius $b\sqrt n Q/2$ projects injectively modulo that sublattice. This ball contains an open cube of side $b\sqrt{n/k}\,Q$. Its volume is at most the sublattice determinant, proving the claim. The argument is the packing form of Minkowski's first theorem.

To bound $\rho(L)$ first round a real point to an integer vector at distance at most $\sqrt n/2$. Subtract from the integer vector a representative of its own class given by Lemma~\ref{lem:box}. The result lies in $L$, with an additional cost at most $8\sqrt n Q$. Consequently $A=L/(bQ)$ satisfies
\[
 \tau(A)\ge1,\qquad
 \rho(A)\le C\sqrt n .
\]
Apply Lemma~\ref{lem:samples} to $A$ and restrict the resulting map to classes of $z/(bQ)$ for $z\in\Z^n$. Multiplying the output by $bQ$ gives a map $f$ on $\Z/N\Z$ with
\begin{equation}\label{eq:common}
 |f(x)-f(y)|\asymp\min\{Q,d_2(x,y)\}.
\end{equation}
The replacement of $bQ$ by $Q$ in the minimum changes the constants by at most a numerical factor.

Write $D_0=\min(Q,d_2(x,y))$. For every $p$, comparison on a minimizing Euclidean representative and the box estimate give
\[
 d_p(x,y)\le n^{1/p}d_2(x,y),\qquad
 d_p(x,y)\le8n^{1/p}Q.
\]
Thus $D_0\ge d_p/(8n^{1/p})$. For $p\le2$ we have $D_0\le d_p$. For $2\le p<\infty$ the real norm comparison gives $D_0\le n^{1/2-1/p}d_p$. On a minimizing $p$-representative $z$, integrality gives
\[
 d_2(x,y)^2\le\sum_i|z_i|^2
                  \le\sum_i|z_i|^p=d_p(x,y)^p .
\]
Hence $D_0\le Q^{1-2/p}d_2(x,y)^{2/p}\le Q^{1-2/p}d_p$. At infinity use $d_\infty\ge1$ for distinct points and $d_2\le\sqrt n\,d_\infty$. Taking the better upper bound proves the distortion estimate for \eqref{eq:common}. Use the Gaussian isometry of Chapter~\ref{ch:norm} for other target exponents.

\section{Obstructions using a fixed number of coordinates}

For a uniform group element $x$, at least half the time
\[
 d_p(x,0)\ge b n^{1/p}Q\qquad\text{for every }p .
\]
Indeed the integer $\ell_1$ ball of radius $bnQ$ contains at most $(2e(bQ+1/2))^n$ points by adding unit cubes and using the volume of an $\ell_1$ ball. This is less than $N/2$ since $2e(b+1/128)<1/2$. Use $d_p\ge n^{1/p-1}d_1$.

For $p\le2$ use the signed generator walk of Lemma~\ref{lem:orders}. Lemma~\ref{lem:qwalk} with the square root gap gives a lower bound $cn^{1/p}/q$ on distortion, as the step lengths are at most one. For the remaining range let
\[
 h=\lfloor\min(n,Q^2)\rfloor .
\]
Choose a uniform $h$-element subset $I$ of the $n$ indices. For each selected index independently take the coefficient zero with probability $1/2$ and each of $-1,1$ with probability $1/4$. Use their linear combination as a symmetric step $W$. Every realization has $d_p(W,0)\le h^{1/p}$, also for $p=\infty$.

For a character with phases $x_i$ put $u_i=1-\sin^2(\pi x_i)$. Its eigenvalue is the average of $\prod_{i\in I}u_i$ over all $I$. This is at most $(\sum_i u_i/n)^h$. For clarity, averaging any two entries while keeping their sum fixed leaves all terms involving exactly one of them unchanged in total and increases or preserves the sum of the terms involving both, because their product increases. Repeatedly average the largest and smallest entries. The sum of squared deviations from the mean decreases by half the squared range at each step, hence the range tends to zero. Continuity gives the claimed inequality.

Since $\sin^2(\pi x_i)\ge4x_i^2$, every nontrivial eigenvalue is bounded above by
\[
 (1-4b^2/Q^2)^h\le e^{-4b^2 h/Q^2}.
\]
As $h\le Q^2$, the gap is at least $ch/Q^2$. Apply Lemma~\ref{lem:qwalk} with $q\ge2$ to a noncontracting $L$-Lipschitz map. We obtain
\[
 c n^{1/p} Q\le C q \frac{Q}{\sqrt h}Lh^{1/p}.
\]
Rearrangement gives $L\ge c n^{1/p}h^{1/2-1/p}/q$, which proves Theorem~\ref{th:random} since $h\ge\min(n,Q^2)/2$.

The fixed count $h$ gives a step bound for all moments without any further tail estimate.

\section{Two limiting regimes}

If $N=64^n$ and $n$ tends to infinity, the metric $d_\infty$ has bounded diameter on the event of Lemma~\ref{lem:box}. Its Hilbert distortion stays bounded, even though the worst-case distortion of normed tori with cube unit ball is at least $c\sqrt n$. If instead $N\ge n^{n/2}$ in addition to the standing assumption, then all $p\ge2$ give $A_p=\sqrt n$. For $1\le p\le2$ the formula remains $n^{1/p}$ throughout.

For fixed $Q$ the walk used for $p\le2$ has constant gap. The first part of Lemma~\ref{lem:qwalk} consequently gives a lower estimate of order $n^{1/p}/q$ also for $1\le q<2$, with constants depending on $Q$. In the range of growing $Q$ the distinction between gap and square root gap matters. We leave the full transition there for these targets open.

\chapter{The number of generators}\label{ch:cayley}

\section{An extremal problem on a given group}

Let $G$ be a finite Abelian group of order $N\ge2$, of rank $r$. A pair means $\{g,-g\}$ with $g\ne0$, counted once even for $2g=0$. Write $s(G)$ for the number of available pairs. If $G[2]$ is the subgroup killed by two, then
\[
 s(G)=(N+|G[2]|-2)/2 .
\]
Indeed $|G[2]|-1$ nonidentity elements are self-inverse and all others come in pairs. For $r\le d\le s(G)$ set
\[
 C_q(G,d)=\max_S c_q(G,d_S),
\]
where $S$ ranges over generating sets of exactly $d$ distinct pairs and $d_S$ is unweighted word distance. A generating tuple of minimal size uses distinct pairs, so every such $d$ is possible.

Newman and Rabinovich \cite{NR} constructed metrics of logarithmic distortion from Abelian Cayley graphs. Here we keep both the group and the number of pairs fixed. The number of inverse pairs may differ by a factor of nearly two from the degree. This distinction will matter near the minimum number of generators in Chapter~\ref{ch:code}.

\begin{theorem}\label{th:cayley}
For all admissible $d$ and $1\le q<\infty$,
\[
 C_q(G,d)\le C\min\{d,\log(2N/d)\}.
\]
For $d\ge2r$ and $2\le q<\infty$,
\[
 C_q(G,d)\ge(c/q)\min\{d,\log(2N/d)\}.
\]
For cyclic groups the two estimates apply for every admissible $d$ in the indicated target ranges.
\end{theorem}

\section{The two upper estimates}

Choose an orientation for each pair and map $\Z^d$ onto $G$ by the listed elements. Write $L$ for the kernel. Since $G$ is finite this is a full lattice. The quotient word metric is the $\ell_1$ quotient on integer points, while the Euclidean quotient distance is the restriction of the metric of $\T_L$. In fact every difference of representatives is an integer vector and the entire lattice of shifts is available in both minima. Hence
\[
 \delta_L\le d_S\le\sqrt d\,\delta_L .
\]
Theorem~\ref{th:main} gives Hilbert distortion at most $Cd$, in dimension $O(d\log(2d))$. In particular for small $d$ this bound has no dependence on the order of the group.

For the second estimate take a maximal subset $A\subset G$ with all pair distances greater than two. Radius-one balls about it are disjoint and each contains at least $d+1$ points, so $|A|\le N/(d+1)$. Choose $a(x)\in A$ at distance at most two from each $x$ by maximality. By Bourgain's theorem \cite{Bourgain}, there is a noncontracting map $f$ of $A$ into Hilbert space with Lipschitz constant at most $C\log(2|A|)$. For $|A|=1$ take a constant map. Use
\[
 x\longmapsto f(a(x))\oplus e_x
\]
with mutually orthonormal $e_x$. Rounding decreases distances at least eight by at most half. For distances less than eight the orthogonal coordinates give separation $\sqrt2$ on distinct points. Since a nonzero distance increases by at most a factor five under rounding, the upper Lipschitz constant is at most $C'\log(2N/d)$. This part uses only unit ball size and the minimum positive distance. Composition with the Gaussian isometry gives the two upper bounds for $L_q$.

\section{Up to a constant times the logarithm of the order}

Assume $2r\le d\le100\log N$. We may take $d$ above a sufficiently large numerical constant, since otherwise the trivial lower bound one suffices after adjusting $c$. Take $d$ independent uniform samples. The chance of a zero or a repeated inverse pair is at most $d/N+2\binom d2/N$. As $N\ge e^{d/100}$, this tends to zero. Lemma~\ref{lem:orders} therefore gives a choice of exactly $d$ pairs which generate and whose signed walk has gap at least $8b^2/Q^2$, $Q=N^{1/d}$.

We need a lower bound on a typical distance that compensates for the possible small gap. If $Q\ge64$, the integer $\ell_1$ count from Chapter~\ref{ch:random} gives at most
\[
 (2e(bQ+1/2))^d<N/2
\]
points at distance at most $bdQ$. If $Q<64$, the number of words of length at most $l$, counted up to commutation, is bounded above by $\binom{2d+l}{l}$. Indeed record the $2d$ nonnegative signed multiplicities and add a slack variable so the total is $l$. Some multiplicities give the same point, which only improves the upper bound. For $l=\lfloor a d\rfloor$ and a sufficiently small numerical $a>0$, the logarithm of this count is at most
\[
 ad\log(e(2+a)/a)<d/200.
\]
Here $\binom{m}{l}\le(em/l)^l$ for $l\ge1$ and the bound increases with $l$ for $m=2d+l$. The case $l=0$ is immediate. Since $\log N\ge d/100$, the count is less than $N/2$ for large $d$. As $Q<64$ this still gives median distance at least $cdQ$.

All steps have length one. The square root gap bound of Lemma~\ref{lem:qwalk} gives distortion at least $cd/q$ for $q\ge2$. This proves the stated lower bound throughout this range. For bounded $Q$ the same conclusion with a constant depending on its bound follows for all $q\ge1$ from the other part of that lemma.

\section{More than a logarithmic number of pairs}

Suppose $d>100\log N$. If $N\le2d+1$ then $\log(2N/d)$ is bounded and there is nothing to prove. Write
\[
 H=\log(2N/d),\qquad k=\lceil32 H\rceil .
\]
It suffices to handle $H$ above a large absolute threshold. In this range $k\le d/2$ since $H\le\log N$ for $d\ge2$. We use a large collection of steps whose short sums stay in a small set, then add a much smaller random collection to obtain a spectral gap.

Write $G$ as a product of cyclic groups of orders at least two. Take the largest initial product $B$ of order $h<2d+1$, allowing the trivial product. In the next cyclic factor take the interval of residues $0,\ldots,m-1$ for $m=\lceil(2d+1)/h\rceil$. The factor has at least $m$ elements by maximality. Take $A$ to be the product of $B$ with this interval, fixing all remaining coordinates at zero. Then
\[
 2d+1\le |A|=hm\le4d+2 .
\]
Thus $A\cup(-A)$ supplies at least $d$ nonzero pairs. Sums of at most $l$ of its elements take at most $h(2lm+1)\le C d(l+1)$ values. Reduction modulo the cyclic order cannot increase this count.

Choose $d-k$ such pairs and let $\nu$ be uniform on the nonzero elements in those pairs. The law is symmetric. Fourier Parseval with unnormalized character expectations gives
\[
 \sum_\chi|\widehat\nu(\chi)|^2=N\sum_x\nu(x)^2
                         \le N/(d-k).
\]
At most $8N/d$ nontrivial characters can have $\widehat\nu(\chi)>1/2$. Draw $k$ independent uniform group elements and let $\eta$ be their symmetrized empirical law. For each fixed nontrivial character, $\widehat\eta(\chi)$ is an average of independent real parts of mean zero in $[-1,1]$. Hoeffding's inequality gives
\[
 \PP\{\widehat\eta(\chi)>1/2\}\le e^{-k/8}.
\]
Because $(8N/d)e^{-k/8}\le4e^{-3H}<1$ for the range in question, choose the jumps so every exceptional character passes this second test.

The walk with law $(\nu+\eta)/2$ has every nontrivial multiplier at most $3/4$, hence generates. Its nonzero support uses at most $d$ pairs. Fill vacancies caused by zero or repeated pairs using unused pairs from $A\cup(-A)$. There are enough because that set already supplied $d$ pairs. Retain the original walk with its original probabilities. Its support consists only of allowed steps and possibly a holding step. Uniformity on the final generating set is unnecessary for Lemma~\ref{lem:qwalk}.

All words of length at most $l$ now give at most
\[
 C d(l+1)\binom{2k+l}{l}
\]
points, by separating structured summands from multiplicities of the $k$ jumps. Take $l=\lfloor aH\rfloor$. Since $k\le34H$ for large $H$, a sufficiently small absolute $a$ ensures
\[
 \log\binom{2k+l}{l}\le aH\log(e(68+a)/a)<H/2.
\]
The count is below $N/2=d e^H/4$ for large $H$. Thus the median distance is at least $cH$. The constant gap gives the required lower bound for every $q\ge1$ in this range. This proves Theorem~\ref{th:cayley}, since for cyclic groups the only missing value $d=1$ has the bound by $c_q\ge1$.

\section{What the rank restriction does}

The random character estimate used the upper bound $k^r$ for the number of characters of order $k$. A group with a large elementary Abelian factor can have many characters of very small order. Near a minimal generating set one cannot simply discard these characters. For example, every generating set of $r$ pairs on $\F_2^r$ is a basis. The corresponding metric is Hamming distance, whose ordinary real coordinate embedding has Hilbert distortion at most $\sqrt r$. The proposed order $d$ from the sparse range would be incorrect there. We next give an estimate that retains information about the excess over the rank.

\chapter{Redundancy over a prime field}\label{ch:code}

\section{The transition near a basis}

Fix a prime $p$ and consider $G=\F_p^r$. Here $p$ denotes the characteristic throughout the chapter. For each allowable $d$ let $W_p(r,d)=C_2(G,d)$. The redundancy $t=d-r$ counts the number of linear relations in a generating list, in the sense of the dimension of the space of relations.

\begin{theorem}\label{th:code}
For every allowable $r\le d\le2r$,
\[
 W_p(r,d)\asymp_p\sqrt{d(d-r+1)}.
\]
Consequently for all allowable counts,
\[
 W_p(r,d)\asymp_p
 \min\big\{\sqrt{d(d-r+1)},\,\log(2p^r/d)\big\}.
\]
\end{theorem}

At zero redundancy the order is $\sqrt d$. Adding a fixed positive proportion of the rank as redundant generators makes the maximum linear in $d$. For example, an excess of order $\sqrt r$ yields order $r^{3/4}$. We prove both bounds using the code of relations. Sampling a short coordinate list gives the upper map, and repeating every coordinate of a smaller code gives the lower example. The latter construction has a small ordinary spectral gap. Its useful gap will apply to translations in a particular subgroup.

\section{Testing projections of cosets}

Choose one element per pair. The map from $\F_p^d$ determined by the generators has kernel $C$ of dimension $t$. For $x,y\in\F_p^d$ put
\[
 D([x],[y])=\min_{c\in C}\wt(x-y-c),
\]
where $\wt$ counts nonzero coordinates. The quotient word metric satisfies
\begin{equation}\label{eq:hamming}
 D\le d_S\le\lfloor p/2\rfloor D.
\end{equation}
Indeed a word of length $l$ uses at most $l$ coordinates, and a nonzero coefficient can be represented by a signed integer of absolute value at most $\lfloor p/2\rfloor$.

At each power of two $a\le d$ with $a\ge1$, draw an ordered list $I$ of
\[
 k_a=\left\lceil(d/a)(t\log p+\log2)\right\rceil
\]
independent uniform indices in $[d]$. Repeated indices are allowed. Write $x_I$ for the restricted vector and $C_I$ for the image of $C$ under that restriction. Map $[x]$ to the unit coordinate vector indexed by $x_I+C_I$ in the Euclidean space with basis the cosets of $C_I$. This is well defined since a change of representative projects into $C_I$.

Use the direct sum over all lists weighted by the square roots of their probabilities. Multiply by $a$ at scale $a$ and take the direct sum over scales, obtaining $F$. Its squared distances are
\begin{equation}\label{eq:list}
 |F([x])-F([y])|^2
 =2\sum_a a^2\,\PP_I\{(x-y)_I\notin C_I\}.
\end{equation}
Suppose $D([x],[y])\ge a$. For each $c\in C$ the probability of missing all the nonzero coordinates of $x-y-c$ is at most $(1-a/d)^{k_a}\le e^{-ak_a/d}$. A union bound over $p^t$ words gives probability at most $1/2$ that the projected cosets agree. Choose the largest power of two below or equal to the positive distance $D$. Equation \eqref{eq:list} gives separation at least $a\ge D/2$.

Across an edge, the projected coset can change only if the changed coordinate is selected. The probability is at most $k_a/d$. Thus the squared edge length is bounded by
\begin{align*}
 2\sum_a a^2 k_a/d
 &\le2(t\log p+\log2)\sum_a a
                 +\frac2d\sum_a a^2\\
 &\le C d(1+t\log p).
\end{align*}
The triangle inequality along a shortest word gives the upper Lipschitz bound, and \eqref{eq:hamming} gives noncontraction up to a factor at most $2\lfloor p/2\rfloor$. This proves the asserted upper estimate. The initial dimension can be large. If desired, the Johnson--Lindenstrauss lemma \cite{JL} on these $p^r$ points reduces it to $O(r\log p)$ with a numerical loss.

\section{A repeated code}

Assume $1\le t\le d/2$. There exists a linear code $C_0\subset\F_p^{2t}$ of dimension $t$ with
\begin{equation}\label{eq:codegap}
 \min_{0\ne u\in C_0}\wt(u)\ge c_p t,\qquad
 \min_{0\ne v\in C_0^\perp}\wt(v)\ge c_p t .
\end{equation}
Indeed, for a uniform subspace of this dimension the probability of containing any given nonzero vector is $(p^t-1)/(p^{2t}-1)<p^{-t}$. The dual has the same distribution. Choose $c_p>0$ sufficiently small that
\[
 \sum_{j\le c_p t}\binom{2t}{j}(p-1)^j\le p^{t/2}.
\]
This follows from the binary entropy estimate with parameter $c_p/2$ after bounding $(p-1)^j$ by $(p-1)^{c_p t}$. A union bound proves existence for large $t$, and a smaller $c_p$ works for the finite remaining values since nonzero weights are at least one. The union of the Hamming balls of radius $c_pt$ around all codewords of $C_0$ has relative size at most $p^{-t/2}$. Thus a uniform vector has distance at least $c_pt$ from $C_0$ with probability bounded below by $1-p^{-1/2}$.

Let $b=\lfloor d/(2t)\rfloor$. Define $R:\F_p^{2t}\to\F_p^d$ by repeating each coordinate $b$ times in a disjoint block and padding with zeros in the remaining coordinates. Form
\[
 C=R C_0,\qquad X=\F_p^d/C,\qquad
 H=R(\F_p^{2t})/C\subset X.
\]
The quotient has dimension $d-t=r$. Since $b\ge d/(4t)$, every nonzero word of $C$ has weight at least $bc_pt\ge c_pd/4$. For $d$ sufficiently large in terms of $p$ this exceeds two. Hence the coordinate images in $X$ are nonzero and distinct up to sign. Indeed zero or a collision would give a word of weight one or two. The images generate $X$ and give exactly $d$ pairs. Bounded $d$ needs only the trivial lower bound.

For $h$ uniform in $H$, the distance $D(h,0)$ has the law of $b$ times the distance of a uniform vector of $\F_p^{2t}$ to $C_0$. Every allowed correction is a repeated word, so minimization commutes with multiplication of the weight by $b$. The preceding ball count and \eqref{eq:hamming} imply
\begin{equation}\label{eq:largeH}
 \E_{h\in H} d_S(h,0)^2\ge c'_p d^2 .
\end{equation}

\section{The frequencies that detect the subgroup}

The dual of the repeated code can have weight-two words, for example a difference of coordinates in one repeated block when $b\ge2$. Testing the minimum weight of the entire dual loses the dependence on $t$. Instead average translations by the subgroup $H$.

Characters of $X$ are indexed by $v\in C^\perp$ with the pairing $\exp(2\pi i\,v\cdot x/p)$. The character is nontrivial on $H$ exactly when $R^{\mathsf T}v\ne0$. Since $v$ annihilates $R C_0$, we have $R^{\mathsf T}v\in C_0^\perp$. The transpose sums entries over repeated blocks, implying
\[
 R^{\mathsf T}v\ne0
 \quad\Longrightarrow\quad
 \wt(v)\ge\wt(R^{\mathsf T}v)\ge c_p t .
\]
Let $f$ be a noncontracting Hilbert embedding with Lipschitz constant $L$. With uniform measures on $X$ and $H$, Parseval and \eqref{eq:largeH} give
\begin{align*}
 c'_p d^2
 &\le \E_{x,h}|f(x+h)-f(x)|^2\\
 &=2\sum_{v\in C^\perp:\ R^{\mathsf T}v\ne0}
                    |\widehat f(v)|^2 .
\end{align*}
Here $|\cdot|$ denotes the Hilbert norm also in the complexified target. Averaging a nontrivial character of $H$ gives zero, while the trivial characters contribute no difference. On the other hand for the coordinate images $e_j$ we have
\begin{align*}
 dL^2&\ge\sum_{j=1}^d\E_x|f(x+e_j)-f(x)|^2\\
 &\ge4\sin^2(\pi/p)\sum_{v\in C^\perp}
                 \wt(v)|\widehat f(v)|^2 .
\end{align*}
Each nonzero entry has squared chord at least $4\sin^2(\pi/p)$. Combining the estimates gives $L^2\ge c''_p d t$.

For $t=0$ take $C=0$ and $H=X$. Every nontrivial character has weight at least one and the mean squared Hamming distance to zero is at least $d^2(1-1/p)^2$ by Jensen's inequality. The same pair of estimates gives $L^2\ge c_p d$. Together these prove the first formula of Theorem~\ref{th:code}.

When $d\le2r$, $\log(2p^r/d)\ge c_p d$ for all allowable counts, by $r\ge d/2$ for large $d$ and positivity for bounded $d$. The square root in the formula is at most $d$. For $d\ge2r$ it lies between $d/\sqrt2$ and $d$, and Theorem~\ref{th:cayley} applies. This proves the second formula.

\chapter{Finite translation quotients}\label{ch:clifford}

\section{A bound in terms of subgroup order}

We return to a torus with a product metric. If one starts with a rectangular lattice and passes to a superlattice of finite index $k$, can the cost of this operation be bounded in terms of $k$ alone? The following result gives such a bound. It also handles a relation subgroup of a product of finite cycles. We state the hypothesis in metric terms to identify the property of translations used in the proof.

An isometry of a metric space is a Clifford translation if its displacement is constant. Let a finite group $H$ act on $X$ by such isometries, and set
\[
 \ell(h)=d(x,hx),\qquad
 \delta([x],[y])=\min_{h\in H}d(x,hy).
\]
Here $\ell$ is independent of $x$, satisfies $\ell(h^{-1})=\ell(h)$ and is subadditive under multiplication. The orbit distance is a metric because the group is finite and acts isometrically. We call a metric Hilbertian if it is realized isometrically by distances in a real Hilbert space.

\begin{theorem}\label{th:clifford}
For a Hilbertian metric on $X$ and a finite group of Clifford translations as above,
\[
 c_2(X/H)\le C\sqrt{\log(2|H|)} .
\]
This order is sharp along a sequence of groups acting by translations on binary cubes with the square root of Hamming distance.
\end{theorem}

For the general setting of orbit metrics see \cite{MQV,Anderson}. Here the displacement is constant on the subset $X$ equipped with its given metric. For example a rotation of a Euclidean circle has constant chord displacement on that circle. The ambient plane need not have this property.

\section{Gaussian kernels averaged over an orbit}

Let $f$ be an isometric realization. For $t>0$ let $\phi_t(x)$ be unit vectors with inner products $e^{-t d(x,y)^2}$. These kernels are classical \cite{Schoenberg}. Explicitly take the Hilbert sum of
\[
 e^{-t|f(x)|^2}\sqrt{(2t)^j/j!}\, f(x)^{\otimes j}
 \quad(j\ge0),
\]
where the zeroth tensor power is one. Summing the exponential series gives the stated inner products, including unit norm. Put
\[
 D_t=\sum_{h\in H} e^{-t\ell(h)^2},\qquad
 F_t([x])=\frac{\sum_{h\in H}\phi_t(hx)}{\sqrt{|H|D_t}}.
\]
These are well-defined unit vectors, with inner product
\[
 K_t(x,y)=D_t^{-1}\sum_{h\in H}e^{-t d(x,hy)^2}.
\]
Indeed the double sum of orbit inner products groups according to a relative group element, and the normalizing denominator is independent of the orbit.

Fix representatives attaining $d(x,y)=\delta([x],[y])=\delta$. For $h\in H$ use the abbreviations
\[
 s=\ell(h)^2,\qquad a=d(x,hy)^2,\qquad
 b=d(hx,y)^2=d(x,h^{-1}y)^2.
\]
Expanding squared distances gives
\[
 \frac{a+b}{2}-s
 =\ip{f(x)-f(y)}{f(hx)-f(hy)}\in[-\delta^2,\delta^2].
\]
By convexity $(e^{-ta}+e^{-tb})/2\ge e^{-t(s+\delta^2)}$. Averaging under inversion gives
\begin{equation}\label{eq:cliffupper}
 |F_t([x])-F_t([y])|^2=2(1-K_t(x,y))\le2t\delta^2.
\end{equation}

We need a more precise estimate for far translations. If $\sqrt s\ge2\delta$, then
\begin{equation}\label{eq:remote}
 \frac{e^{-ta}+e^{-tb}}2-e^{-ts}
 \le C_0\min(1,t\delta^2)e^{-ts/8}.
\end{equation}
Indeed $a,b\ge s/4$ and $|a-s|,|b-s|\le(5/2)\sqrt s\,\delta$ by the triangle inequality. Taylor's formula at $s$ and the four-point identity above bound the excess by
\[
 t\delta^2e^{-ts}+\tfrac{25}{8} t^2s\delta^2e^{-ts/4}.
\]
This is at most $C_0t\delta^2e^{-ts/8}$ because $u e^{-u/8}$ is bounded on the positive half-line. Also the excess is at most $e^{-ts/4}$, proving \eqref{eq:remote}. The cancellation to second order in $\delta$ lets a single scale handle a long interval with no new displacements.

\section{Allocating the scales}

For $j\in\Z$ let $R_j=2^j$, $m_j=\#\{h:\ell(h)\le R_j\}$ and $a_j=\log(m_{j+1}/m_j)$. Use the finite set of active indices for which $a_j>0$. The sum of the $a_j$ is at most $\log|H|$, also for actions with a kernel. The number of active indices is at most $4\log|H|/\log2$. Indeed for such $j$ take $h$ with $R_j<\ell(h)\le2R_j$. The set of elements of length at most $R_j/4$ and its left translate by $h$ are disjoint by subadditivity. Both lie in the length ball of radius $4R_j$. Thus $m_{j+2}\ge2m_{j-2}$ and summing the corresponding logarithmic differences proves the count.

Define for active $j$
\[
 q_j=1+\sum_{l\ge-2}2^{-\max(l,0)}a_{j+l}.
\]
Then
\begin{equation}\label{eq:charges}
 \sum_{j\ {\rm active}}q_j\le C\log |H|,
 \qquad
 \log\frac{m_{j+l+1}}{m_{j-2}}\le2^l q_j\quad(l\ge0).
\end{equation}
For the first estimate, sum the geometric weights for each fixed increment. For the second, every increment from $j-2$ through $j+l$ has coefficient at least $2^{-l}$.

Take a large numerical $B$, let $t_j=Bq_j/R_j^2$ and form
\[
 \Psi([x])=\frac1{|H|}\sum_{h\in H}f(hx)
       \ \oplus\!\bigoplus_{j\ {\rm active}} R_j F_{t_j}([x]).
\]
The first coordinate is $1$-Lipschitz by averaging aligned representatives. The squared Lipschitz bound for the sum is at most $1+2B\sum q_j$ by \eqref{eq:cliffupper}. We show that some coordinate always separates a pair by a fixed multiple of $\delta$.

\section{Inside a band and across a gap}

For an active index abbreviate $R=R_j$, $t=t_j$, $q=q_j$. Suppose first $R/2\le\delta\le4R$. We have $D_t\ge m_{j-2}e^{-tR^2/16}$. In the numerator of $K_t$, displacements at most $8R$ contribute at most $m_{j+3}e^{-tR^2/4}$ because every distance is at least $\delta$. For $\ell(h)>8R$ use $d(x,hy)\ge\ell(h)-\delta\ge\ell(h)/2$. Group into shells $(2^lR,2^{l+1}R]$ and use \eqref{eq:charges} to obtain
\[
 K_t(x,y)\le e^{4q-3Bq/16}
 +\sum_{l\ge3}\exp\!\left(2^l q-Bq(4^l/4-1/16)\right).
\]
This is at most $1/2$ for a sufficiently large numerical $B$, uniformly since $q\ge1$. Therefore the coordinate at this scale separates by at least $R\ge\delta/4$.

Now suppose $0<\delta\le R/2$ and every element of length at most $R$ has length at most $\delta/2$. Let $D_{\rm in}$ be the contribution of those elements to $D_t$. Then
\[
 D_{\rm in}\ge m_j e^{-t\delta^2/4}\ge m_j e^{-tR^2/16}.
\]
Their contribution to the numerator is at most $e^{-3t\delta^2/4}D_{\rm in}$. The deficit is at least $c_0\min(1,t\delta^2)D_{\rm in}$ with $c_0=1-e^{-3/4}$. For the other elements apply \eqref{eq:remote}, pairing inverse terms inside each shell. Their total excess divided by $D_{\rm in}$ is at most
\[
 C_0\min(1,t\delta^2)
 \sum_{l\ge0}\exp\!\left(2^lq-Bq(4^l/8-1/16)\right).
\]
For $B\ge32$ the series is bounded by $\sum_{l\ge0}e^{-B4^l/32}$. Take $B$ large enough that this is below both one and $c_0/(2C_0)$. The same series bounds $(D_t-D_{\rm in})/D_{\rm in}$, using $e^{-ts}$ directly. Thus $D_t\le2D_{\rm in}$ and
\[
 1-K_t(x,y)\ge(c_0/4)\min(1,t\delta^2).
\]
As $tR^2\ge1$ and $\delta\le R$, multiplication by $R$ gives separation at least $c\delta$.

If $\delta>0$ lies in no band, take the least active $j$ with $R_j\ge2\delta$ when it exists. Every earlier active $i$ has $R_i<2\delta$ and therefore $\delta>4R_i$ by exclusion of its band. Every positive length at most $R_j$ lies in one of these earlier shells and is thus below $\delta/2$. This is exactly the gap case. If no such $j$ exists all lengths are at most $\delta/2$. Expanding the squared difference between the two orbit means yields
\[
 \frac1{|H|}\sum_{h\in H}\big(d(x,hy)^2-\ell(h)^2\big)
 \ge 3\delta^2/4 .
\]
For the equality with squared difference, subtract half the two within-orbit average squared distances from the between-orbit average. This also covers the trivial action and proves the upper bound.

\section{Sharpness and rectangular tori}

Give $\F_2^{2k}$ the Euclidean metric inherited from binary coordinates. It equals the square root of Hamming distance. Let the code $C_0$ of dimension $k$ from the binary construction act by translations. Every displacement is constant. The coordinate walk on the quotient has constant gap, and at least half the cosets have Hamming distance at least $c k$ from zero by the same entropy bound. The orbit distance is the square root of the quotient Hamming distance. Applying \eqref{eq:walk} gives Hilbert distortion at least $c\sqrt k$, proving the sharpness claim for $|H|=2^k$.

For a rectangular torus replace each geodesic circle by its chord metric. The product in Euclidean sum is Hilbertian, invariant under translations, and differs from the original distance by at most a factor $\pi/2$ after normalization. These comparisons survive taking minima over a finite subgroup. If $\Lambda$ contains a rectangular lattice $\Lambda_0$ of index $k=[\Lambda:\Lambda_0]$, the quotient by $\Lambda/\Lambda_0$ is exactly $\T_\Lambda$. Thus
\[
 c_2(\T_\Lambda)\le C\min\{\sqrt n,\sqrt{\log(2k)}\}.
\]
The first term uses Theorem~\ref{th:main}. The second also works for translation quotients of products of finite cycles with the Euclidean sum of their geodesic metrics, since only the same chord comparison is required.

\chapter{Powers of cycles of arbitrary order}\label{ch:modular}

\section{A uniform formula}

We finish the generator problem for powers of one cyclic group. In this chapter $q\ge2$ is an integer modulus and the target is always Hilbert space. Write $A=\Z/q\Z$. The least number of generators of $A^r$ is $r$, by reduction modulo any prime divisor of $q$ and the standard basis. Let $W_q(r,d)=C_2(A^r,d)$ as in the prime case.

\begin{theorem}\label{th:modular}
For every $q\ge2$, $r\ge1$ and every admissible $d$, with universal comparison constants,
\[
 W_q(r,d)\asymp
 \min\left\{d,\sqrt{d\big(1+(d-r)\log q\big)},
                        \log(2q^r/d)\right\}.
\]
\end{theorem}

Theorem~\ref{th:code} describes the fixed-prime case with a direct elementary map. The new issue is uniformity. A single extra generator can yield linear distortion when $\log q$ has order at least $d$, whereas for fixed $q$ it gives order $\sqrt d$. Over composite moduli one must also account for words whose entries generate only a small subgroup of $A$.

Write $|v|_1,|v|_2$ for the $\ell_1$ and Euclidean norms of coordinatewise shortest signed representatives of $v\in A^m$. Ties at $q/2$ do not affect the norms. The first is the Lee length. For a list of $d$ generating pairs the associated surjection $A^d\to A^r$ has kernel $C$ of order $q^t$, where $t=d-r$. Collecting coefficients gives the quotient of Lee distance as the word distance. It lies between the quotient Euclidean product distance and $\sqrt d$ times that distance. The finite cycle conclusion of Chapter~\ref{ch:clifford} applied to translations by $C$ bounds the distortion of the Euclidean quotient by $C_1\sqrt{1+t\log q}$. This proves the middle upper bound. The others follow from Theorem~\ref{th:cayley}.

For $d\ge2r$ the middle term is at least a numerical multiple of $d$, so that theorem supplies the lower bound as well. For $r\le d\le2r$, the logarithm $\log(2q^r/d)$ is at least $cd$ by $q\ge2$ and $r\ge d/2$, reducing the task to the first two terms.

\section{A code over a ring}

Suppose $1\le t\le d/2$. Define
\[
 m=\min\{d,\lceil 2t(1+\log q)\rceil\},\qquad
 S=q^{t/m},\qquad Q=q/S.
\]
Then $m\ge2t$, $m/t\le3+2\log q$, $S\ge e^{0.15}$ and $Q\ge\sqrt q$. The lower bound on $S$ follows from $\log q/(3+2\log q)\ge0.15$ at $q=2$ and monotonicity thereafter.

\begin{lemma}\label{lem:graphcode}
For all sufficiently large $m$ one can choose a matrix $M$ over $A$ with $m-t$ rows and $t$ columns such that
\[
 C_0=\{(u,Mu):u\in A^t\}
\]
has no nonzero word supported on at most two coordinates, and every nonzero element of $C_0^\perp$ has Lee length at least $cm S$. Here the orthogonal subgroup is defined by the standard pairing modulo $q$. For any such graph, a uniform element of $A^m$ has Lee distance at least $cmQ$ from $C_0$ with probability at least $1/2$.
\end{lemma}
\begin{proof}
Let $N_m(v)$ count the integer vectors in dimension $m$ of $\ell_1$ norm at most $mv$. We use
\begin{align}
 N_m(v)&\le[2e(v+1/2)]^m,\label{eq:lee1}\\
 N_m(v)&\le\exp(Cm\sqrt v)\qquad(0<v\le1).\label{eq:lee2}
\end{align}
The first is the unit cube count. For the second weight a vector by $\exp(-|z|_1/\sqrt v)$, so each counted vector contributes at least $e^{-m\sqrt v}$. The full sum is
\[
 \left(1+\frac{2}{e^{1/\sqrt v}-1}\right)^m\le e^{2m\sqrt v}.
\]
Thus $C=3$ suffices.

Choose $M$ with independent uniform entries. For a fixed word $w=(w',w'')$ of additive order $a>1$, membership in $C_0^\perp$ requires $w'=-M^{\mathsf T}w''$. In particular $w''$ must itself have order $a$, since otherwise the order of the pair would be smaller. In that case each dot product with an independent column is uniform on the unique subgroup of $A$ of order $a$. This follows because the image of the dot product map is generated by the entries of $w''$. The probability of membership is therefore at most $a^{-t}$.

All entries of such $w$ have signed representatives divisible by $g=q/a$. Dividing by $g$ and counting even the integer vectors that fail the exact order condition, the expected number of nonzero dual words of Lee length at most $cmS$ is at most
\begin{equation}\label{eq:divisors}
 \sum_{a\mid q,\ a>1} a^{-t}\big(N_m(cS/g)-1\big).
\end{equation}
We prove convergence to zero uniformly in the parameters as $m$ grows, choosing $c$ sufficiently small once.

\smallskip\noindent\emph{Small divisors $g\le S/10$.}
Since $q^t=S^m$, \eqref{eq:lee1} bounds a summand by
\[
 [2e(c+g/(2S))]^m g^{t-m}
             \le 2^{-m}g^{-m/2}.
\]
The sum tends to zero even over all integers $g\ge1$.

\smallskip\noindent\emph{Larger $g$ with $a\ge q^{1/4}$.}
Now $cS/g<10c$. By \eqref{eq:lee2} each term is at most $\exp(Cm\sqrt{10c})S^{-m/4}$. Only $g\le cmS$ can contribute, because below length one the count is one. The total is bounded by
\[
 cm\,e^{Cm\sqrt{10c}}S^{1-m/4}.
\]
As $\log S\ge0.15$, this tends to zero uniformly for sufficiently small $c$.

\smallskip\noindent\emph{Orders $1<a<q^{1/4}$.}
Here $S/g=Sa/q\le q^{-1/4}$. Using $m/t\le3+2\log q$ and boundedness of $(3+2\log q)q^{-1/8}$ gives
\[
 N_m(cS/g)\le e^{Cm\sqrt c\,q^{-1/8}}\le2^{t/2}
\]
after another uniform reduction in $c$. Thus each term is at most $a^{-t/2}$. For any prescribed error choose a large threshold $T$ so the sum over all integers $a\ge2$ is below it for $t\ge T$. For $t<T$, the inequality $m\le T(3+2\log q)$ forces $cm q^{-1/4}<1$ uniformly for large $m$. Then all these terms vanish. This proves the desired uniform convergence of \eqref{eq:divisors}.

For the primal code, a nonzero word supported on at most two positions has input $u$ supported on one or two positions and output $Mu$ supported on at most one. At each order $a>1$ there are at most $2m^2a^2$ such inputs. Each output coordinate is uniform in the subgroup of order $a$, independently across rows. The probability that all but at most one are zero is at most $m a^{-(m-t-1)}$ by a union bound over the free position. The sum of the products over $a\ge2$ tends to zero since $m-t\ge m/2$. Hence a graph satisfying both code conditions exists for large $m$.

Finally, the fraction covered by Lee balls of radius $cmQ$ about the $q^t$ words is at most $N_m(cQ)/Q^m$, using $Q^m=q^{m-t}$. For $Q\ge10$ this is at most $2^{-m}$ by \eqref{eq:lee1} with small $c$. For $\sqrt2\le Q<10$ it is at most $(e^{C\sqrt{10c}}/\sqrt2)^m$ by \eqref{eq:lee2}, below $1/2$ for large $m$.
\end{proof}

\section{Repetition and the visible part of the spectrum}

If $m$ is below the threshold of the lemma and $m=d$, a universal reduction of the final constant makes the trivial lower bound sufficient. If $m<d$ and $m$ is bounded, then $q$ is bounded as well by the definition of $m$. Use $M=0$. The two Lee length bounds still hold after reducing $c$, since every nonzero length is at least one and at least half the points are outside $C_0$. The support condition will be enforced after repetition in this case.

Let $b=\lfloor d/m\rfloor$ and let $R:A^m\to A^d$ repeat each coordinate $b$ times and pad with zeros. Form
\[
 C=R C_0,\quad X=A^d/C,\quad H=R(A^m)/C.
\]
One copy of each of the first $t$ input coordinates gives a projection of $C$ isomorphically onto $A^t$. Subtracting the unique codeword with those coordinates leaves the remaining $d-t$ coordinates free, so $X\cong A^{d-t}$ even for composite $q$. Nonzero words of $C$ have support above two by the lemma or, in the bounded $m$ case, by taking $d$ large enough that $b\ge3$. The bounded remaining values of $d$ need only the trivial lower bound. The standard coordinate images thus give exactly $d$ distinct nonzero inverse pairs.

The distance in the quotient word metric for $h$ uniform in $H$ has the law of $b$ times the Lee distance of a uniform point of $A^m$ to $C_0$. As $bm\ge d/2$,
\[
 \E_h d_S(h,0)^2\ge c d^2 Q^2.
\]
Characters of $X$ are indexed by $v\in C^\perp$ using the pairing modulo $q$. Those nontrivial on $H$ satisfy $0\ne R^{\mathsf T}v\in C_0^\perp$. For each such $v$ we claim
\begin{equation}\label{eq:visible}
 |v|_2^2\ge c m S^2 .
\end{equation}
If $m=d$, repetition is the identity, and Cauchy--Schwarz gives this from $|v|_1\ge cmS$. If $m<d$, then $S\le e^{1/2}$ by the definition of $m$. Signed representatives have integer entries, and the triangle inequality for addition modulo $q$ gives
\[
 |v|_2^2\ge |v|_1\ge |R^{\mathsf T}v|_1\ge cm S.
\]
Boundedness of $S$ yields \eqref{eq:visible} also in this case.

As in Chapter~\ref{ch:code}, a noncontracting Hilbert embedding $f$ with Lipschitz constant $L$ satisfies
\begin{align*}
 c d^2 Q^2&\le 2\sum_{v:\ R^{\mathsf T}v\ne0}|\widehat f(v)|^2,\\
 dL^2&\ge\frac{16}{q^2}\sum_{v\in C^\perp}|v|_2^2|\widehat f(v)|^2 ,
\end{align*}
where both sums are over characters of $X$. The second line uses $\sin(\pi u/q)\ge2u/q$ for $0\le u\le q/2$ on the absolute values of signed coordinates. Since $SQ=q$, \eqref{eq:visible} yields $L^2\ge cdm$. The definition of $m$ gives $m\asymp\min(d,1+t\log q)$ for $t\ge1$. This is the desired lower estimate.

For $t=0$ use $X=H=A^d$ with standard generators. The mean Lee length in one coordinate is $q/4$ for $q$ even and $(q^2-1)/(4q)$ for $q$ odd by summation, hence at least $q/8$. Every nontrivial character has squared signed length at least one. Applying the same two Fourier estimates with the pairwise lower bound $c d^2 q^2$ gives $L^2\ge c d$. This completes Theorem~\ref{th:modular}.

\chapter{Scope and further questions}\label{ch:end}

\section{Which hypotheses enter which estimates?}

The Euclidean theorem uses the slicing theorem \cite{KL} through a covariance estimate on a Voronoi cell. It uses the range argument in \cite{LRR} in the form proved in Chapter~\ref{ch:lift}. The two additional hypotheses of Chapter~\ref{ch:cover} enter only upper bounds for general norms. In particular every argument about a finite group in Chapters~\ref{ch:random}--\ref{ch:modular} is independent of both. In the table, \emph{none} means neither input of Chapter~\ref{ch:cover}.

\begin{center}\small
\begin{tabular}{@{}p{.44\linewidth}p{.26\linewidth}p{.2\linewidth}@{}}
\toprule
Setting & Upper order & Inputs\\
\midrule
Euclidean torus & $\sqrt n$ & none\\
Arbitrary norm & $n$ & none\\
Covariance one & $\sqrt{P(K)}\,R(K)$ & \ref{in:cover}\\
Covariance one & $R(K)$ & \ref{in:cover}, \ref{in:kls}\\
Volume test & $\log^{5/2}(2n)V(K)$ & \ref{in:cover}\\
Vector or matrix, $p\le2$ & Thm.~\ref{th:examples} & none\\
Vector or matrix, $p>2$ & Thm.~\ref{th:examples} & \ref{in:cover}\\
Random cyclic metric & $A_p$ & none\\
Finite translations & $\sqrt{\log(2|H|)}$ & none\\
\bottomrule
\end{tabular}
\end{center}

All finite witness lower bounds are unconditional.

\section{Remaining questions}

\paragraph{Dimension.}
The truncated metric of Chapter~\ref{ch:normal} requires order $n\log n$ coordinates at constant distortion for determinant-one lattices. The proof uses many separated points and a bounded image diameter. It leaves room for a different embedding of the full metric in dimension $O(n)$ at distortion $O(\sqrt n)$. Even a linear dimension estimate for stable tori by a direct construction that avoids a unit truncation would be informative.

\paragraph{Two volume parameters.}
The section parameter $\Delta(K)$ yields finite lower bounds and the quotient parameter $V(K)$ is no larger. A logarithm-free upper bound by $C\Delta(K)$ would give a characterization of $D_2(K)$ by sections alone. A bound by $CV(K)$ would also compare the two affine quantities up to a universal factor. The proof in Chapter~\ref{ch:volume} passes through a single threshold in the spectrum of a contact average. Simultaneous use of several spectral ranges would have to account for their interaction in the support function.

\paragraph{Dependence on the target.}
For a fixed finite witness one cannot expect its lower distortion to grow indefinitely with the dimension uniformly in all target exponents. Indeed a space of $M$ points embeds isometrically in $\ell_\infty^M$ by the vector of distances to those points. The same coordinates in $\ell_q^M$ give distortion at most $M^{1/q}$. For which growing $q$ do finite witnesses still give the worst order?

\paragraph{Mixed cyclic factors.}
Can one extend Theorem~\ref{th:modular} to arbitrary products of cyclic groups using their invariant factors? By Theorem~\ref{th:cayley} only $r\le d<2r$ remains.

\clearpage
\phantomsection\addcontentsline{toc}{chapter}{Bibliography}
\begingroup
\raggedright

\endgroup
\end{document}